\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{inklink}{HTML}{1C3B57}
\definecolor{shadegray}{HTML}{EAEAEA}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink]{hyperref}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Pp}{\mathcal{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Pl}{\mathrm{Pl}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\dTV}{d_{\mathrm{TV}}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\la}{\lambda}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\dmax}{\mathfrak{d}}
\newcommand{\energy}{\mathcal{E}}
\newcommand{\Sturm}{\mathrm{Sturm}}
\newcommand{\sine}{\mathrm{sine}}

\title[The largest and typical degrees of the symmetric group]{The largest and typical degrees of the symmetric group}
\author{Verity Nwabuisi}
\email{verity.nwabuisi@usm.edu}
\date{December 2026}

\begin{document}

\begin{abstract}
We determine the exact asymptotic constant governing the largest irreducible representation degree of the symmetric group, construct an explicit partition achieving it, and prove that every near-maximizer crystallizes locally into a Sturmian Maya configuration. The proof rewrites the hook-length formula in Maya coordinates as a weighted sum of squared interval discrepancies, up to lower-order terms. Evaluating this sum on the discrete sine process recovers Bufetov's entropy constant and settles Vershik and Kerov's 1985 conjecture on almost-sure convergence of the Plancherel information along the Plancherel growth process, under any coupling across ranks. As a consequence, we obtain the asymptotics of Plancherel-typical Kronecker coefficients and explicit bounds for the largest one.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Main results}

How large can an irreducible representation of the symmetric group $S_n$ be, and how large is a typical one? Writing $f^\la$ for the dimension of the irreducible representation indexed by a partition $\la \vdash n$, Burnside's identity $\sum_{\la\vdash n} (f^\la)^2 = n!$ places the natural scale at $\sqrt{n!}$. Yet both the maximal degree $M_n := \max_{\la\vdash n} f^\la$ and a typical degree drawn from the \emph{Plancherel measure} $\Pl_n(\la) := (f^\la)^2/n!$ fall below $\sqrt{n!}$ by a subfactorial factor $\exp(-\Theta(\sqrt{n}))$.

In 1985, Vershik and Kerov~\cite{VK85} posed two foundational problems about the \emph{Plancherel information} $I_n(\la) := -\log \Pl_n(\la) = 2\log(\sqrt{n!}/f^\la)$: to prove that $n^{-1/2}\log(\sqrt{n!}/M_n)$ converges to a constant $\dmax > 0$, and to establish an almost-sure Shannon--McMillan--Breiman law $I_n(\Lambda_n)/\sqrt{n} \to H$ along the Plancherel growth process. Recently, Aggarwal and Elboim~\cite{AE26} proved that the limit $\dmax$ exists with error $O(1/\log n)$, noting that they had no formula for $\dmax$ and no reason to expect one.

In this paper we derive a closed-form series for $\dmax$, prove that near-maximizers crystallize locally into Sturmian configurations, and resolve Vershik and Kerov's almost-sure entropy conjecture from the same discrete energy identity. Set $c_h := \log\frac{h^2}{h^2 - 1}$ for integers $h \ge 2$, and define
\begin{equation}\label{eq:d-formula}
 \dmax := \frac{1}{2}\left[\frac{8}{\pi^2}\log\pi + \sum_{h=2}^{\infty} c_h\left(\frac{8h^2}{\pi^2} - \frac{4h}{\pi}\cot\frac{\pi}{2h}\right)\right] = 0.7003423461344487\ldots.
\end{equation}

Set $p(x) := \pi^{-1}\arccos(x/2)$ for $|x| \le 2$, with $p(x) := 1$ for $x < -2$ and $p(x) := 0$ for $x > 2$. Identify each partition $\la$ with its \emph{Maya configuration} $\eta(\la) \in \{0,1\}^\Z$, where $\eta_i(\la) := \ind_{\{i \in \{\la_r - r : r \ge 1\}\}}$. For $p \in [0,1]$, let $\Sturm_p$ denote the \emph{Sturmian} shift-invariant law on $\{0,1\}^\Z$ generated by $\eta_j = \lfloor (j+1)p + \Theta\rfloor - \lfloor jp + \Theta\rfloor$ with $\Theta \sim \mathrm{Unif}[0,1)$ (so $\Sturm_0 = \delta_{\mathbf{0}}$ and $\Sturm_1 = \delta_{\mathbf{1}}$).

\begin{maintheorem}[Maximal degrees and Sturmian crystallization]\label{thm:max}
With $\dmax$ given by \eqref{eq:d-formula}, the maximal dimension $M_n = \max_{\la\vdash n} f^\la$ satisfies
\[
 \log M_n = \tfrac{1}{2}\log(n!) - \dmax\sqrt{n} + O(n^{1/3}\log n).
\]
\begin{enumerate}
\item The single-threshold rounding partition $\la_{\mathrm{rnd}} \vdash n$ constructed in Section~\ref{subsec:rounding} keeps its particle count in every integer interval within $1$ of its unrounded expectation and satisfies $\log f^{\la_{\mathrm{rnd}}} = \frac{1}{2}\log(n!) - \dmax\sqrt{n} + O(n^{1/4})$.
\item Let $\la^{(n)} \vdash n$ be any sequence with $\log(M_n/f^{\la^{(n)}}) = o(\sqrt{n})$. Fix $C_1 \ge 2$ and draw $a$ uniformly from $[-C_1\sqrt{n}, C_1\sqrt{n}] \cap \Z$. Then $(a/\sqrt{n}, (\eta_{a+j}(\la^{(n)}))_{j\in\Z})$ converges weakly on $[-C_1, C_1] \times \{0,1\}^\Z$ to $(2C_1)^{-1}\dd x\,\Sturm_{p(x)}$.
\item Writing $\operatorname{dist}(u,\Z) := \min_{m\in\Z}|u - m|$, for every fixed integer $k \ge 1$ the number of boxes of hook length $k$ in any such $\la^{(n)}$, divided by $\sqrt{n}$, converges to $\int_{-2}^2 \min(p(x), 1 - p(x), \operatorname{dist}(kp(x),\Z))\dd x$. In particular, every near-maximizer has $(4/\pi + o(1))\sqrt{n}$ removable corners.
\end{enumerate}
\end{maintheorem}

Table~\ref{tab:numerics} compares Theorem~\ref{thm:max} with the exact maxima for $n\le45$ and with $\la_{\mathrm{rnd}}$ up to $n=10^{10}$. The error term is not optimal; Section~\ref{sec:finite} discusses the next order.

Recall that the \emph{Plancherel growth process} is the Markov chain $(\Lambda_n)_{n\ge 1}$ that adds one box to $\Lambda_n$ with transition probability $f^{\Lambda_{n+1}}/((n+1)f^{\Lambda_n})$, whose marginal at rank $n$ is $\Pl_n$. Set
\begin{equation}\label{eq:H-formula}
 H := \frac{8}{\pi^2}\!\left(\log(2\pi) + 2\sum_{k=1}^{\infty}\frac{\log k}{4k^2 - 1}\right) = 1.8770283063\ldots.
\end{equation}

\begin{maintheorem}[Almost-sure Plancherel entropy]\label{thm:typical}
With $H$ given by \eqref{eq:H-formula}, let $(\Lambda_n)_{n\ge 1}$ be any sequence of random partitions with marginal laws $\Lambda_n \sim \Pl_n$, without any assumption on how different ranks are coupled. Then almost surely
\[
 I_n(\Lambda_n) = H\sqrt{n} + O\bigl(n^{1/4}\log^3(n + 2)\bigr).
\]
In particular, $I_n(\Lambda_n)/\sqrt{n} \to H$ almost surely along the Plancherel growth process.
\end{maintheorem}

Theorem~\ref{thm:typical} and an exact second-moment calculation give the typical law for Kronecker coefficients, and Theorem~\ref{thm:max} with two elementary inequalities of Pak, Panova and Yeliussizov~\cite{PPY19} bounds the largest one. Write $g(\la,\mu,\nu)$ for the multiplicity of $S^\nu$ in $S^\la \otimes S^\mu$, set $K_n := \max_{\la,\mu,\nu\vdash n} g(\la,\mu,\nu)$, and let $\dTV(\mu,\nu) := \frac{1}{2}\sum_\omega |\mu(\omega) - \nu(\omega)|$ denote total variation distance.

\begin{maintheorem}[Maximal and typical Kronecker coefficients]\label{thm:kron}
\leavevmode
\begin{enumerate}
\item With $\dmax$ given by \eqref{eq:d-formula},
\[
 \tfrac{1}{2}\log(n!) - \Bigl(2\dmax + \tfrac{\pi}{\sqrt6}\Bigr)\sqrt{n} + o(\sqrt{n}) \le \log K_n \le \tfrac{1}{2}\log(n!) - \dmax\sqrt{n} + O(n^{1/3}\log n).
\]
\item Let $\la, \mu, \nu \sim \Pl_n$ be independent and set $g := g(\la,\mu,\nu)$. Under any coupling across ranks, almost surely $g > 0$ eventually and
\[
 \log g = \tfrac{1}{2}\log(n!) - \tfrac{3}{2}H\sqrt{n} + O\bigl(n^{1/4}\log^3(n + 2)\bigr).
\]
Moreover, the probability measure on ordered triples proportional to $g^2$ lies within total variation distance $O(n^{-1})$ of $\Pl_n^{\otimes 3}$.
\end{enumerate}
\end{maintheorem}

\subsection{Discrete crystallization and the hook-energy identity}

By the hook-length formula, the measures $\Prb_{n,\beta}(\la) \propto (f^\la)^\beta$ form a discrete one-dimensional log gas on $\Z$, interpolating between Plancherel measure ($\beta = 2$) and maximal representations ($\beta = \infty$). In the continuum setting on $\R$, Sandier and Serfaty~\cite{SS15} proved that logarithmic repulsion at $\beta = \infty$ crystallizes particles locally into an evenly spaced lattice of spacing $1/p$. On the integer lattice $\Z$, an evenly spaced progression of irrational density $p \in (0,1)$ cannot exist. Its closest integer analogue is a Sturmian sequence, whose count in every interval of length $h$ stays within $1$ of $hp$ (Figure~\ref{fig:local-global}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_local_global.pdf}
\caption{Same global shape, different local structure. (a)~Rotated Young diagrams of size $n=225$: a uniform random partition ($\beta=0$) over its limit curve, a Plancherel random partition ($\beta=2$), and the rounding partition $\la_{\mathrm{rnd}}$ of Section~\ref{subsec:rounding} ($\beta=\infty$), both over $\Omega_{225}$. Each box marks a point where the local particle density is $p=0.436$. (b)~The local limits at that density, drawn as the edge of the diagram, with holes as horizontal steps and particles as vertical steps, beside the line of slope $p/(1-p)$: independent sites, the discrete sine process, and the Sturmian law of Theorem~\ref{thm:max}(2). The shaded band is one particle wide; circles mark points outside it. Only the Sturmian path stays inside, and the difference is the source of the gap $H-2\dmax$.}
\label{fig:local-global}
\end{figure}

In the rotated-boundary coordinates of Vershik and Kerov~\cite{VK85} and Aggarwal and Elboim~\cite{AE26}, this crystallization is obscured. Their exact formula splits the Plancherel information into $\frac{1}{8}\theta_n(f_\la) + \tilde\theta(f_\la) + \bar\theta_n(f_\la)$, where $\theta_n$ is a squared $\dot{H}^{1/2}$ seminorm measuring how closely the boundary $f_\la$ hugs the rescaled limit shape $\Omega_n$, $\bar\theta_n \ge 0$ penalizes exterior boxes, and $\tilde\theta$ is a positive sum over hook lengths penalizing short hooks. Both $\theta_n$ and $\tilde\theta$ have order $\sqrt{n}$, and they pull in opposite directions: hugging $\Omega_n$ closely forces rapid slope changes, which create short hooks.

Passing directly to Maya coordinates merges these two competing contributions into a single strictly convex quadratic form. Around the smoothed arcsine profile $\rho_i := \int_i^{i+1} p(y/\sqrt{n})\dd y$, set $x_i := \eta_i(\la) - \rho_i$, $U_j := \sum_{i<j} x_i$, and $X_{a,h} := U_{a+h} - U_a = \sum_{a\le i < a+h} x_i$. Because the discrete second difference of $\log|i - j|$ is negative at every lag $h \ge 2$---namely $-c_h = \log(1 - h^{-2})$---Proposition~\ref{prop:second-diff} rewrites the logarithmic interaction as a weighted sum of squared interval discrepancies. Putting $B_0 := \frac{8}{\pi^2}\log\pi$ and $\|U\|_\infty := \sup_{j\in\Z}|U_j|$, Proposition~\ref{prop:basic} yields
\begin{equation}\label{eq:hero}
 I_n(\la) = B_0\sqrt{n} + \sum_{h=2}^{\infty} c_h \sum_{a\in\Z} X_{a,h}^2 + W(\la) + O\bigl((1 + \|U\|_\infty)\log(2\sqrt{n})\bigr),
\end{equation}
where $W(\la) \ge 0$ vanishes whenever $\eta(\la)$ matches the vacuum $\eta_i^0 := \ind_{i<0}$ outside $[-\lceil 2\sqrt{n}\rceil, \lceil 2\sqrt{n}\rceil)$. When a sequence of diagrams has local shift-invariant law $\sigma_x$ of density $p(x)$ near $x \in (-2,2)$, its normalized information is therefore governed by
\begin{equation}\label{eq:energy-functional}
 \energy(\sigma_\bullet) := B_0 + \sum_{h=2}^{\infty} c_h \int_{-2}^{2} v_h(\sigma_x)\dd x,
 \qquad
 v_h(\sigma) := \E_\sigma\!\left[\left(\sum_{0\le i<h}(\eta_i - p)\right)^2\right].
\end{equation}

At every density $p \in [0,1]$, the Sturmian law $\Sturm_p$ minimizes $v_h(\sigma)$ simultaneously for all $h \ge 2$, attaining the exact integer-rounding lower bound $q(hp) := \{hp\}(1 - \{hp\})$. Integrating $q(hp(x))$ over $(-2,2)$ produces $A_h := \frac{8h^2}{\pi^2} - \frac{4h}{\pi}\cot\frac{\pi}{2h}$ and gives $\energy(\Sturm_{p(\bullet)}) = 2\dmax$.

At $\beta = 2$, the bulk local limit of $\Pl_n$ near $x = 2\cos(\pi p)$ is the \emph{discrete sine process} $\sine_p$~\cite{BOO00}, the determinantal point process on $\Z$ with correlation kernel $K_p(i,j) := \frac{\sin(\pi p(i-j))}{\pi(i-j)}$ (equal to $p$ when $i = j$). Its integrated interval variance evaluates to $S_h := \frac{8}{\pi^2}\sum_{k=1}^h \frac{1}{2k-1}$ (Lemma~\ref{lem:Sh}), giving $\energy(\sine_{p(\bullet)}) = H$. Thus the gap $H - 2\dmax \simeq 0.47634$ equals $\sum_{h=2}^\infty c_h(S_h - A_h)$. Moreover, because \eqref{eq:hero} expresses $I_n$ as a quadratic sum of interval discrepancies, clipping and applying Pemantle and Peres's concentration inequality for strong Rayleigh measures~\cite{PP14} upgrades Bufetov's $L^p$ theorem~\cite{Buf12} to the summable tail bound of Theorem~\ref{thm:typical}.

\subsection{Background and organization}

The numerical history of $M_n$ was notoriously deceptive. Early tabulations by Bivins, Metropolis, Stein, and Wells~\cite{BMSW54} and by McKay~\cite{McK76} led McKay to conjecture $M_n \ge n^{-1}\sqrt{n!}$, which failed at $n = 81$. Burnside's identity and the Hardy--Ramanujan asymptotic $|\Pp_n| = \exp((\pi\sqrt{2/3}+o(1))\sqrt{n})$ yield $M_n \ge \sqrt{n!}\exp(-(\pi/\sqrt{6}+o(1))\sqrt{n})$, while Vershik and Kerov~\cite{VK85} proved the upper bound $M_n \le \sqrt{n!}\exp(-(c_{\mathrm{VK}}+o(1))\sqrt{n})$ with $c_{\mathrm{VK}} = 2(\pi-2)/\pi^2$. Subsequent experiments by Kerov and Pass~\cite{KP92} and Duzhin and Vasilyev~\cite{DV16} favored existence of $\dmax$ (the \emph{Vershik--Kerov--Pass conjecture} in~\cite{Pak21}), whereas Vershik and Pavlov~\cite{VP09} doubted it, before Aggarwal and Elboim~\cite{AE26} proved existence.

On the Plancherel side, Bufetov~\cite{Buf12} proved convergence in probability and in $L^p$ to $H$ using the determinantal structure of Poissonized Plancherel measure~\cite{BOO00,Joh01}, and Mkrtchyan~\cite{Mkr14} extended this to Schur--Weyl measures. Almost-sure convergence along the Plancherel growth process remained open~\cite[\S 1.2]{Buf12}.

Section~\ref{sec:prelim} recalls Maya coordinates, the smoothed arcsine profile, and a small worked example. Section~\ref{sec:energy} proves the discrete second-difference identity and the hook-energy expansion \eqref{eq:hero}. Section~\ref{sec:max} constructs $\la_{\mathrm{rnd}}$ and proves Theorem~\ref{thm:max}. Section~\ref{sec:typical} evaluates the Poissonized mean and proves Theorem~\ref{thm:typical}. Section~\ref{sec:kron} deduces Theorem~\ref{thm:kron}, and Section~\ref{sec:finite} presents finite-$n$ data and final remarks.

\section{Maya coordinates, rotated boundaries, and a small example}\label{sec:prelim}

\subsection{Partitions, Maya configurations, and hook lengths}

Identify a partition $\la = (\la_1, \la_2, \ldots) \vdash n$ (padded with trailing zeros) with its Young diagram in English notation, having $\la_r$ boxes in row $r$ and $\la'_c$ boxes in column $c$, where $\la'$ is the conjugate partition. The \emph{hook} of a box $(r,c) \in \la$ consists of $(r,c)$, the $\la_r - c$ boxes to its right, and the $\la'_c - r$ boxes below it; its \emph{hook length} is
\[
 h_\la(r,c) := (\la_r - c) + (\la'_c - r) + 1.
\]
A \emph{removable corner} is a box of hook length $1$, whose deletion leaves a Young diagram. The hook-length formula states that $f^\la = n!/\prod_{(r,c)\in\la} h_\la(r,c)$.

In the Maya configuration $\eta_i(\la) := \ind_{\{i \in \{\la_r - r : r \ge 1\}\}}$, call a site $i \in \Z$ a \emph{particle} if $\eta_i = 1$ and a \emph{hole} if $\eta_i = 0$. The empty partition gives the \emph{vacuum} $\eta_i^0 := \ind_{i<0}$. A binary sequence $\eta \in \{0,1\}^\Z$ equals $\eta(\la)$ for a unique partition $\la$ if and only if $\eta_i = \eta_i^0$ for all large $|i|$ and $\eta$ has zero \emph{net charge}, meaning $\sum_{i\in\Z} (\eta_i - \eta_i^0) = 0$. Listing the particles in decreasing order $b_1 > b_2 > \cdots$ recovers $\la_r := b_r + r$: the parts are weakly decreasing since $b_r - b_{r+1} \ge 1$, and zero net charge forces $b_r = -r$ for all large $r$.

Shifting the $r$-th vacuum particle from $-r$ to $\la_r - r$ increases $\sum_i (i + \frac{1}{2})\eta_i$ by $\la_r$, so
\begin{equation}\label{eq:maya-size}
 \sum_{i\in\Z} \bigl(i + \tfrac{1}{2}\bigr)\bigl(\eta_i - \eta_i^0\bigr) = \sum_{r\ge 1} \la_r = n.
\end{equation}
Moreover, boxes $(r,c) \in \la$ correspond bijectively to pairs $(i,j) \in \Z^2$ with $i > j$, $\eta_i = 1$, and $\eta_j = 0$, via
\[
 i = \la_r - r, \qquad j = c - 1 - \la'_c.
\]
Let us verify both directions. If $(r,c) \in \la$, then $\la_r \ge c$ and $r \le \la'_c$, so $i = \la_r - r \ge c - \la'_c = j + 1 > j$. Since $\la_{\la'_c} \ge c > \la_{\la'_c+1}$, subtracting column heights gives $\la_{\la'_c} - \la'_c > j > \la_{\la'_c+1} - (\la'_c + 1)$, which forces $\eta_j = 0$.

Conversely, given a particle $i$ and a hole $j < i$, let $r \ge 1$ be the index of $i$ counted from the right (so $i = \la_r - r$), put $s := \#\{m > j : \eta_m = 1\} \ge r$, and set $c := j + s + 1$. Then $\la_s - s > j > \la_{s+1} - (s+1)$ rearranges to $\la_s \ge c > \la_{s+1}$, giving $\la'_c = s \ge r$. Since exactly $s - r$ particles lie strictly between $j$ and $i$, we have $i - j \ge s - r + 1$, so $\la_r = i + r \ge c$ and $(r,c) \in \la$. Under this bijection, the hook length is simply the particle--hole distance:
\begin{equation}\label{eq:hook-maya}
 h_\la(r,c) = (\la_r - c) + (\la'_c - r) + 1 = (\la_r - r) - (c - 1 - \la'_c) = i - j.
\end{equation}

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/fig1_maya_maximizer.pdf}
\caption{Left: the self-conjugate maximizer $\la^* = (8,6,5,4,3,2,1,1) \vdash 30$ ($M_{30} = 1{,}865{,}134{,}921{,}890{,}240$) with the hook of box $(2,2)$ (length $h = 9$) shaded. Right: its rotated boundary $f_{\la^*}$ (solid) overlaid on the rescaled limit shape $\Omega_{30}$ (dashed), projected onto its Maya configuration $\eta$ (filled circles for particles $\eta_i=1$, open circles for holes $\eta_j=0$). Box $(2,2)$ corresponds to hole $j = 2 - 1 - 6 = -5$ and particle $i = 6 - 2 = 4$, giving $h = i - j = 9$.}
\label{fig:young}
\end{figure}

\begin{example}[The staircase $(3,2,1) \vdash 6$]\label{ex:staircase}
For $\la = (3,2,1) \vdash 6$, the particles sit at $b_1 = 2$, $b_2 = 0$, $b_3 = -2$, and $b_r = -r$ for $r \ge 4$. Across $i = -5, \ldots, 4$, the Maya configuration alternates cleanly as
\[
 \eta((3,2,1)) = (\ldots, 1,\; \underbrace{1}_{-5},\; \underbrace{1}_{-4},\; \underbrace{0}_{-3},\; \underbrace{1}_{-2},\; \underbrace{0}_{-1},\; \underbrace{1}_{0},\; \underbrace{0}_{1},\; \underbrace{1}_{2},\; \underbrace{0}_{3},\; \underbrace{0}_{4},\; 0, \ldots).
\]
Pairing each particle $i \in \{2, 0, -2\}$ with every hole $j < i$ in $\{1, -1, -3\}$ gives the six particle--hole distances $5, 3, 1$ (from $i = 2$), $3, 1$ (from $i = 0$), and $1$ (from $i = -2$). These are the exact hook lengths of $(3,2,1)$, yielding $f^{(3,2,1)} = 6!/(5 \cdot 3^2 \cdot 1^3) = 16 = M_6$. As we verify in Example~\ref{ex:rnd-small}, the rounding rule of Section~\ref{subsec:rounding} reproduces this exact configuration at $n = 6$.
\end{example}

\subsection{Rotated boundaries and the smoothed arcsine profile}

Throughout the paper, set $t := \sqrt{n}$ and $\ell_t := \log(t + 2)$. The Logan--Shepp--Vershik--Kerov limit shape~\cite{LS77,VK85} is $\Omega(x) := \frac{2}{\pi}(x\arcsin x + \sqrt{1-x^2})$ for $|x| \le 1$ and $\Omega(x) := |x|$ for $|x| \ge 1$. Its rescaling $\Omega_n(x) := 2t\,\Omega(x/(2t))$ has slope $\Omega_n'(x) = \frac{2}{\pi}\arcsin(x/(2t)) = 1 - 2p(x/t)$ for $|x| \le 2t$, and $\Omega_n'(x) = \operatorname{sgn}(x)$ for $|x| > 2t$.

Write $P_j^0 := \min(j,0)$ for $j \in \Z$. For any $\la \vdash n$, define $\widehat{P}_j(\la)$ to be the unique integer sequence with $\widehat{P}_{j+1}(\la) - \widehat{P}_j(\la) = \eta_j(\la)$ agreeing with $P_j^0$ for all large $|j|$. The rotated boundary function $f_\la$ (Figure~\ref{fig:young}) satisfies $f_\la(j) = |j| + 2(P_j^0 - \widehat{P}_j(\la))$ and has slope $1 - 2\eta_j(\la) \in \{-1, 1\}$ on $(j, j+1)$: particles correspond to down steps and holes to up steps.

To build a discrete reference profile whose first variation vanishes on $[-2t, 2t]$, let $A \sim \mathrm{Unif}[0,\pi]$, put $X_0 := 2t\cos A$, and write $y_+ := \max(y,0)$. Define
\[
 P_j := -\E\bigl[(X_0 - j)_+\bigr], \qquad
 \rho_i := P_{i+1} - P_i = \int_i^{i+1} p(y/t)\dd y
\]
for $i, j \in \Z$, using $\Prb(X_0 > y) = p(y/t)$.

To analyze $\rho$ probabilistically, let $Z$ be the mean-preserving randomized rounding of $X_0$ to its adjacent integers: given $X_0 = x$, take $Z = \lfloor x\rfloor + 1$ with probability $\{x\} := x - \lfloor x\rfloor$ and $Z = \lfloor x\rfloor$ with probability $1 - \{x\}$. Because $y \mapsto (y - j)_+$ is affine on every unit interval $[m, m+1]$ with integer endpoints, $\E[(Z - j)_+] = \E[(X_0 - j)_+]$ for all $j \in \Z$. Taking first differences gives
\begin{equation}\label{eq:rho-prob}
 \rho_i = P_{i+1} - P_i = \E\bigl[(Z - i)_+ - (Z - i - 1)_+\bigr] = \Prb(Z > i).
\end{equation}

This probabilistic representation yields four exact identities for $\rho$:
\begin{enumerate}
\item\label{it:rho-support} Since $Z \in [-\lceil 2t\rceil, \lceil 2t\rceil]$, we have $\rho_i = 1$ for $i < -\lceil 2t\rceil$, $\rho_i = 0$ for $i \ge \lceil 2t\rceil$, and $0 < \rho_i < 1$ strictly for every $i \in [-\lceil 2t\rceil, \lceil 2t\rceil)$.
\item Since $-Z \stackrel{d}{=} Z$, we have $\rho_{-1-i} = 1 - \rho_i$ and zero net charge $\sum_{i\in\Z} (\rho_i - \eta_i^0) = \E Z = 0$.
\item For $j < 0$, the identity $\E Z = 0$ gives $P_j^0 - P_j = \E[(j - Z)_+]$. Summing over $j \in \Z$ yields $\sum_{j\ge 0}(Z-j)_+ + \sum_{j<0}(j-Z)_+ = \frac{1}{2}(Z^2 + Z)$, whose expectation is $\frac{1}{2}\E Z^2$. Likewise, $\sum_{i\ge 0}(i+\frac{1}{2})\Prb(Z>i) = \frac{1}{2}\E[Z^2\ind_{Z>0}]$, and symmetry of $Z$ doubles this over $i \in \Z$. Since $\E X_0^2 = 2n$ and $\E[(Z - X_0)^2 \mid X_0] = \{X_0\}(1-\{X_0\}) \in [0, 1/4]$, we obtain
\begin{equation}\label{eq:area-ref}
 \sum_{j\in\Z}\bigl(P_j^0 - P_j\bigr) = \sum_{i\in\Z}\bigl(i + \tfrac{1}{2}\bigr)(\rho_i - \eta_i^0) = \tfrac{1}{2}\E Z^2 \in \bigl[n,\, n + \tfrac{1}{8}\bigr].
\end{equation}
\item\label{it:rho-variance} Letting $Z'$ be an independent copy of $Z$ and $D := Z - Z'$, symmetry of $D$ gives
\[
 \sum_{i\in\Z} \rho_i(1 - \rho_i) = \sum_{i\in\Z}\Prb(Z > i)\Prb(Z' \le i) = \E\bigl[(Z - Z')_+\bigr] = \tfrac{1}{2}\E|D|.
\]
\end{enumerate}

For any $\la \vdash n$, set $x_i := \eta_i(\la) - \rho_i$, $U_j := \sum_{i<j} x_i$, and $X_{a,h} := U_{a+h} - U_a = \sum_{a\le i<a+h} x_i$. Since $\widehat{P}_j(\la) = P_j + U_j$, summation by parts with \eqref{eq:maya-size} and \eqref{eq:area-ref} yields the exact area identity
\begin{equation}\label{eq:area-exact}
 \sum_{j\in\Z}\bigl(P_j^0 - \widehat{P}_j(\la)\bigr)
 = \tfrac{1}{2}\E Z^2 - \sum_{j\in\Z} U_j
 = \tfrac{1}{2}\E Z^2 + \sum_{i\in\Z}\bigl(i + \tfrac{1}{2}\bigr)\bigl(\eta_i(\la) - \rho_i\bigr) = n.
\end{equation}

\subsection{Asymptotic conventions}

Positive constants $C, C', c$ may change from line to line and may depend on parameters declared fixed. We write $A = O(B)$ or $A \lesssim B$ for $|A| \le C|B|$, $A \gtrsim B$ for $B \lesssim A$, and $A \asymp B$ for $cB \le A \le CB$. For $v : \Z \to \R$, write $\|v\|_\infty := \sup_{i\in\Z}|v_i|$ and, when finitely supported, $\TV(v) := \sum_{i\in\Z}|v_{i+1} - v_i|$. For a real function $a$ on an interval, $\TV(a)$ denotes its standard total variation.

\section{The exact hook-energy identity}\label{sec:energy}

In this section we expand the logarithmic hook sum around the smoothed arcsine profile $\rho$. The central step is the discrete second-difference identity (Proposition~\ref{prop:second-diff}), which converts the logarithmic interaction into a nonnegative sum of squared interval discrepancies.

Set $f(k) := \log k$ for integers $k \ge 1$ and $f(0) := 0$. By Stirling's formula, $\log(n!) = 2t^2\log t - t^2 + O(\ell_t)$. By \eqref{eq:maya-size} and \eqref{eq:hook-maya}, the Plancherel information $I_n(\la) = 2\sum_{(r,c)\in\la}\log h_\la(r,c) - \log(n!)$ differs by $O(\ell_t)$ from the energy functional
\begin{equation}\label{eq:Yv}
 Y(v) := t^2 - 2\log t\sum_{i\in\Z}\bigl(i + \tfrac{1}{2}\bigr)(v_i - \eta_i^0) + 2\sum_{i>j} v_i(1 - v_j) f(i - j)
\end{equation}
evaluated at $v = \eta(\la)$. This functional makes sense for every profile $v : \Z \to [0,1]$ agreeing with $\eta^0$ outside a finite interval, and in particular at $v = \rho$.

\begin{proposition}[Hook-energy expansion and height bound]\label{prop:basic}
Fix $C > 0$, and let $\la \vdash n$ satisfy $\max(\la_1, \la'_1) \le Ct$ with $t = \sqrt{n} \ge 2$. Set
\[
 Q(\la) := \sum_{h=2}^{\infty} c_h \sum_{a\in\Z} X_{a,h}^2, \qquad
 W(\la) := -2\sum_{|j|>2t} \operatorname{arcosh}\!\left(\frac{|j|}{2t}\right) U_j.
\]
Then, with implicit constants depending only on $C$,
\begin{equation}\label{eq:basicid}
 I_n(\la) = B_0 t + Q(\la) + W(\la) + O\bigl((1 + \|U\|_\infty)\log(2t)\bigr),
\end{equation}
where $W(\la) \ge 0$, and $W(\la) = 0$ whenever $\eta_i(\la) = \eta_i^0$ for all $i \notin [-\lceil 2t\rceil, \lceil 2t\rceil)$. Moreover, there exists $C' = C'(C)$ such that
\begin{equation}\label{eq:height}
 \|U\|_\infty \le C'\sqrt{(t + Q(\la))\log(2t)}.
\end{equation}
In particular, whenever $I_n(\la) = O(t)$, we have $Q(\la) = O(t)$ and $\|U\|_\infty = O(\sqrt{t\log(2t)})$.
\end{proposition}

We will use the Euler--Maclaurin estimate (for integers $d \ge 0$, with $0^2\log 0 := 0$)
\begin{equation}\label{eq:em}
 \sum_{1\le h < d} (d - h)\log h = \tfrac{1}{2}d^2\log d - \tfrac{3}{4}d^2 + \tfrac{d}{2}\log(2\pi) + O(\log(d + 2)),
\end{equation}
obtained by writing the left-hand side as $d\log((d-1)!) - \sum_{1\le h<d} h\log h$, applying Stirling's formula to the first term, and applying Euler--Maclaurin to $u \mapsto u\log u$ in the second.

\subsection{Evaluating \texorpdfstring{$Y(\rho)$}{Y(rho)}}

Because $\rho$ is the smoothed arcsine profile, the $t^2\log t$ and $t^2$ terms in $Y(\rho)$ cancel identically, leaving only the linear Euler--Maclaurin boundary term $\frac{8t}{\pi^2}\log(2\pi)$.

\begin{lemma}[Reference energy]\label{lem:Yrho}
Let $D_0 := 2t(\cos A - \cos B)$ for independent $A, B \sim \mathrm{Unif}[0,\pi]$. Then
\begin{equation}\label{eq:D0-moments}
 \E|D_0| = \frac{16t}{\pi^2}, \qquad \E D_0^2 = 4t^2, \qquad \E\bigl[D_0^2\log(|D_0|/t)\bigr] = 4t^2,
\end{equation}
and the reference energy satisfies $Y(\rho) = \frac{8t}{\pi^2}\log(2\pi) + O(\log(2t))$.
\end{lemma}

\begin{proof}
Because $\cos$ is even, we may take $A, B$ independent and uniform on $[0, 2\pi]$ and write $\cos A - \cos B = -2\sin\frac{A+B}{2}\sin\frac{A-B}{2}$. The linear map $(A,B) \mapsto (A+B, A-B)$ preserves Haar measure on $(\R/2\pi\Z)^2$, so modulo $\pi$ the angles $\Phi := \frac{A+B}{2}$ and $\Psi := \frac{A-B}{2}$ are independent and uniform on $[0,\pi)$. Thus $|D_0|/t \stackrel{d}{=} 4|\sin\Phi\sin\Psi|$.

Direct integration gives $\frac{1}{\pi}\int_0^\pi \sin u\dd u = \frac{2}{\pi}$ and $\frac{1}{\pi}\int_0^\pi \sin^2 u\dd u = \frac{1}{2}$. For the logarithmic integral, put $\gamma_0 := \frac{1}{\pi}\int_0^\pi \log(\sin u)\dd u$. Using $\sin(2u) = 2\sin u\cos u$ and the symmetry $\sin(\pi - u) = \sin u$ gives $2\gamma_0 = \frac{1}{\pi}\int_0^\pi \log(\frac{1}{2}\sin 2u)\dd u = -\log 2 + \gamma_0$, hence $\gamma_0 = -\log 2$. Writing $\sin^2 u = \frac{1}{2}(1 - \cos 2u)$ and integrating by parts gives
\[
 \frac{1}{\pi}\int_0^\pi \cos(2u)\log(\sin u)\dd u = -\frac{1}{2\pi}\int_0^\pi \sin(2u)\frac{\cos u}{\sin u}\dd u = -\frac{1}{\pi}\int_0^\pi \cos^2 u\dd u = -\frac{1}{2},
\]
and therefore $\frac{1}{\pi}\int_0^\pi \sin^2 u\log(\sin u)\dd u = \frac{1}{4} - \frac{1}{2}\log 2$. Independence of $\Phi$ and $\Psi$ now yields $\E|D_0| = 4t(2/\pi)^2 = 16t/\pi^2$, $\E D_0^2 = 16t^2(1/2)^2 = 4t^2$, and
\[
 \E\bigl[D_0^2\log(|D_0|/t)\bigr] = 4t^2\log 4 + 32t^2\,\E[\sin^2\Phi]\,\E[\sin^2\Psi\log\sin\Psi] = 4t^2,
\]
proving \eqref{eq:D0-moments}.

Next, let $Z, Z'$ be independent copies of the rounded variable in \eqref{eq:rho-prob}, and put $D := Z - Z'$. For every integer $h \ge 1$, symmetry of $D$ gives
\[
 \sum_{j\in\Z} \rho_{j+h}(1 - \rho_j) = \sum_{j\in\Z}\Prb(Z' \le j < Z - h) = \E\bigl[(D - h)_+\bigr] = \tfrac{1}{2}\E\bigl[(|D| - h)_+\bigr].
\]
Substituting this, \eqref{eq:area-ref}, and \eqref{eq:em} into \eqref{eq:Yv}, and using $\E D^2 = 2\E Z^2 = 4t^2 + O(1)$, we obtain
\[
 Y(\rho) = t^2 - 2t^2\log t + \tfrac{1}{2}\E\bigl[D^2\log|D|\bigr] - \tfrac{3}{4}\E D^2 + \tfrac{1}{2}\log(2\pi)\E|D| + O(\log(2t)).
\]

To replace $D$ by $D_0$, set $\eps := D - D_0$, so $|\eps| \le 2$ and $\E[\eps \mid D_0] = 0$. Define $\psi(y) := \frac{1}{2}y^2\log|y| - \frac{3}{4}y^2$, which satisfies $\psi''(y) = \log|y|$ for $y \ne 0$. When $|D_0| \le 3$, both $|D| - |D_0|$ and $\psi(D) - \psi(D_0)$ are $O(1)$. When $|D_0| > 3$, the variables $D$ and $D_0$ share the same sign, so $\E[|D| - |D_0| \mid D_0] = 0$. Moreover, Taylor's theorem gives
\[
 \psi(D) - \psi(D_0) = \psi'(D_0)\eps + \tfrac{1}{2}\psi''(\xi)\eps^2
\]
for some $\xi$ with $1 \le |\xi| \le 4t + 2$. Taking conditional expectation given $D_0$ kills the linear term and yields $\E[\psi(D) - \psi(D_0) \mid D_0] = O(\log(2t))$. Thus replacing $D$ by $D_0$ changes $Y(\rho)$ by $O(\log(2t))$. Finally, \eqref{eq:D0-moments} gives
\[
 \tfrac{1}{2}\E\bigl[D_0^2\log|D_0|\bigr] - \tfrac{3}{4}\E D_0^2 = \tfrac{1}{2}\bigl(4t^2\log t + 4t^2\bigr) - 3t^2 = 2t^2\log t - t^2.
\]
This cancels $t^2 - 2t^2\log t$ identically and leaves $\frac{1}{2}\log(2\pi)\E|D_0| = \frac{8t}{\pi^2}\log(2\pi)$.
\end{proof}

\subsection{First variation}

Substituting $v_i = \rho_i + x_i$ into \eqref{eq:Yv} splits $Y(\eta) - Y(\rho)$ into its linear and quadratic parts:
\begin{equation}\label{eq:Y-expand}
 Y(\eta) - Y(\rho) = -2\sum_{i\in\Z} V_i x_i - \sum_{i,j\in\Z} f(|i - j|) x_i x_j,
 \qquad
 V_i := \bigl(i + \tfrac{1}{2}\bigr)\log t + \sum_{k\ge 1}(\rho_{i+k} + \rho_{i-k} - 1)f(k).
\end{equation}
Because the arcsine measure is the equilibrium measure of the logarithmic potential on $[-2t, 2t]$, the discrete potential $V_i$ is nearly constant across $[-2t, 2t]$ and grows like $-\operatorname{arcosh}(|i|/(2t))$ outside it.

\begin{lemma}[First variation]\label{lem:first-var}
Set $\gamma_i := 0$ for $|i| \le 2t$ and $\gamma_i := \operatorname{arcosh}(|i|/(2t))$ for $|i| > 2t$. For every fixed $C > 0$,
\begin{equation}\label{eq:V-diff}
 V_i - V_{i-1} = -\gamma_i + \eps_i, \qquad \sum_{|i| \le (C+3)t} |\eps_i| = O_C(1).
\end{equation}
Consequently, for every $\la \vdash n$ with $\max(\la_1, \la'_1) \le Ct$, we have $-2\sum_i V_i x_i = W(\la) + O_C(\|U\|_\infty)$ with $W(\la) \ge 0$, and $W(\la) = 0$ whenever $\eta_i(\la) = \eta_i^0$ for all $i \notin [-\lceil 2t\rceil, \lceil 2t\rceil)$.
\end{lemma}

\begin{proof}
Since $\rho_{j-1} - \rho_j = \Prb(Z = j)$ by \eqref{eq:rho-prob}, taking the first difference of $V$ yields
\[
 V_i - V_{i-1} = \log t - \sum_{k\ge 1}\bigl(\Prb(Z = i + k) + \Prb(Z = i - k)\bigr)f(k) = \log t - \E\bigl[f(|i - Z|)\bigr].
\]
Compare this with $\E[\log|i - X_0|] = \frac{1}{2\pi}\int_0^{2\pi}\log|i - 2t\cos\theta|\dd\theta$. Put $\alpha := i/t$ and $z = e^{i\theta}$, and factor $|i - 2t\cos\theta| = t|z^2 - \alpha z + 1| = t|z - r_+|\,|z - r_-|$ with $r_+ r_- = 1$. When $|\alpha| \le 2$, both roots lie on the unit circle; when $|\alpha| > 2$, the larger root has modulus $\frac{1}{2}(|\alpha| + \sqrt{\alpha^2 - 4}) = \exp(\operatorname{arcosh}(|\alpha|/2))$. By Jensen's formula, $\frac{1}{2\pi}\int_0^{2\pi}\log|e^{i\theta} - r|\dd\theta = \log\max(1,|r|)$, so
\[
 \E\bigl[\log|i - X_0|\bigr] = \log t + \gamma_i.
\]
Hence \eqref{eq:V-diff} reduces to $\sum_{|i|\le (C+3)t} |\E[f(|i - Z|) - \log|i - X_0|]| = O_C(1)$. We split each summand at $|i - X_0| = 2$.

\emph{Case 1: $|i - X_0| > 2$.} Write $\delta := Z - X_0 \in (-1,1)$, which satisfies $\E[\delta \mid X_0] = 0$. Second-order Taylor expansion of $\log|i - X_0 - \delta| - \log|i - X_0|$ kills the linear term in conditional expectation and leaves a remainder bounded by $\frac{1}{2}(|i - X_0| - 1)^{-2} \le 2(i - X_0)^{-2}$. Summing over all $i$ with $|i - X_0| > 2$ gives at most $4\sum_{k=2}^\infty k^{-2} = O(1)$ deterministically for every $X_0$.

\emph{Case 2: $|i - X_0| \le 2$.} At most five integers $i$ qualify per $X_0$, and on this event $|f(|i - Z|)| \le \log 3$, contributing $O(1)$. For the logarithmic term, $X_0$ has density $\pi^{-1}(4t^2 - y^2)^{-1/2} \le (2t)^{-1/2}(2t - |y|)^{-1/2}$ on $(-2t, 2t)$, and only indices $|i| \le 2t + 2$ occur. For bulk indices ($2t - |i| \ge 3$), any $y$ with $|i - y| \le 2$ obeys $2t - |y| \ge \frac{1}{3}(2t - |i|)$, so
\[
 \sum_{2t - |i| \ge 3} \E\bigl[\bigl|\log|i - X_0|\bigr|\,\ind_{\{|i - X_0| \le 2\}}\bigr]
 \lesssim t^{-1/2}\sum_{k=3}^{\lceil 2t\rceil} k^{-1/2}\int_{-2}^{2} |\log|s||\dd s = O(1).
\]
Near the endpoints, where $2t - |i| < 3$, at most twelve integers $i$ occur. Setting $u := 2t - |y| \in (0, 5]$ and $r := |i - y| \le 2$, we have
\[
 |\log r|\,u^{-1/2} \le \begin{cases}
 (|\log u| + \log 2)\,u^{-1/2}, & u \le r,\\
 r^{-1/2}|\log r|, & r < u.
 \end{cases}
\]
Both right-hand sides are integrable on $(0,5]$ and $(0,2]$, so these boundary indices also contribute $O(1)$. This proves \eqref{eq:V-diff}.

Finally, since $\max(\la_1, \la'_1) \le Ct$, both $x_i$ and $U_j$ vanish for $|i|, |j| > (C+3)t$. Summing by parts with $x_i = U_{i+1} - U_i$ yields
\[
 -2\sum_{i\in\Z} V_i x_i
 = 2\sum_{j\in\Z} (V_j - V_{j-1})U_j
 = -2\sum_{|j|>2t} \gamma_j U_j + O_C(\|U\|_\infty)
 = W(\la) + O_C(\|U\|_\infty).
\]
For $j > 2t$, $\rho_i = 0$ for all $i \ge j$, so zero net charge gives $U_j = -\sum_{i\ge j} \eta_i(\la) \le 0$. Symmetrically, $U_j = \sum_{i<j}(\eta_i(\la) - 1) \le 0$ for $j < -2t$. Because $\gamma_j > 0$ for $|j| > 2t$, we have $W(\la) \ge 0$, vanishing whenever $\eta_i(\la) = \eta_i^0$ outside $[-\lceil 2t\rceil, \lceil 2t\rceil)$.
\end{proof}

\subsection{The discrete second-difference identity}

We now prove the algebraic identity that dissolves the tension between short hooks and the $\dot{H}^{1/2}$ seminorm: expanding the logarithmic kernel in tent functions $(h - |i - j|)_+$ turns the quadratic form $-\sum f(|i-j|)x_i x_j$ into a weighted sum of squared interval discrepancies.

\begin{proposition}[Discrete second-difference identity]\label{prop:second-diff}
For every integer $L \ge 2$, define the capped logarithm $f_L(k) := f(\min(k,L))$. Let $x : \Z \to \R$ be any finitely supported sequence with $\sum_{i\in\Z} x_i = 0$, and put $U_j := \sum_{i<j} x_i$ and $X_{a,h} := U_{a+h} - U_a$. Then
\begin{equation}\label{eq:triangles}
 -\sum_{i,j\in\Z} f_L(|i - j|) x_i x_j
 = -(\log 2)\sum_{i\in\Z} x_i^2 + \sum_{h=2}^{L-1} c_h \sum_{a\in\Z} X_{a,h}^2 + \log\!\left(\frac{L}{L-1}\right)\sum_{a\in\Z} X_{a,L}^2.
\end{equation}
In particular, letting $L \to \infty$ gives
\begin{equation}\label{eq:triangles-inf}
 -\sum_{i,j\in\Z} f(|i - j|) x_i x_j
 = -(\log 2)\sum_{i\in\Z} x_i^2 + \sum_{h=2}^{\infty} c_h \sum_{a\in\Z} X_{a,h}^2.
\end{equation}
\end{proposition}

\begin{proof}
The discrete second differences of $f_L$ at $h \in \{1, \ldots, L\}$ are
\[
 w_h^{(L)} := f_L(h + 1) - 2f_L(h) + f_L(h - 1) = \begin{cases}
 \log 2, & h = 1,\\
 -c_h = \log(1 - h^{-2}), & 2 \le h < L,\\
 \log(1 - L^{-1}), & h = L.
 \end{cases}
\]
We claim that for all $i, j \in \Z$,
\begin{equation}\label{eq:fL-decomp}
 f_L(|i - j|) - f(L) = \sum_{h=1}^{L} w_h^{(L)} (h - |i - j|)_+.
\end{equation}
Both sides depend only on $d := |i - j|$ and vanish for $d \ge L$. For $1 \le d \le L$, the discrete second difference of $d \mapsto (h - d)_+$ is $\delta_{h,d}$, so both sides of \eqref{eq:fL-decomp} share the same second difference $w_d^{(L)}$. Backward induction from $d = L$ down to $d = 0$ establishes \eqref{eq:fL-decomp}.

Now notice that $(h - |i - j|)_+$ counts the integers $a \in \Z$ for which both $i$ and $j$ lie in $[a, a + h)$, so
\[
 \sum_{a\in\Z} X_{a,h}^2 = \sum_{a\in\Z}\sum_{i,j \in [a,a+h)} x_i x_j = \sum_{i,j\in\Z} (h - |i - j|)_+ x_i x_j.
\]
Multiplying \eqref{eq:fL-decomp} by $-x_i x_j$ and summing over $i, j \in \Z$ eliminates the constant $f(L)$ because $\sum_{i\in\Z} x_i = 0$. This gives \eqref{eq:triangles}. Because $U$ is finitely supported, we have $\sum_a X_{a,L}^2 \le 4\sum_a U_a^2$ uniformly in $L$, so the final term $\log(L/(L-1))\sum_a X_{a,L}^2 = O(L^{-1})$ vanishes as $L \to \infty$, proving \eqref{eq:triangles-inf}.
\end{proof}

In Example~\ref{ex:staircase} ($\la = (3,2,1) \vdash 6$), evaluating \eqref{eq:triangles-inf} at $x = \eta((3,2,1)) - \rho$ gives $\sum_i x_i^2 \simeq 1.93655$, $Q(\la) \simeq 0.88512$, and $-\sum_{i,j} f(|i-j|)x_i x_j = Q(\la) - (\log 2)\sum_i x_i^2 \simeq -0.45719$.

\subsection{Proof of Proposition~\ref{prop:basic} and side-length bound}

\begin{proof}[Proof of Proposition~\ref{prop:basic}]
By \eqref{eq:triangles-inf} applied to $x_i = \eta_i(\la) - \rho_i$, we have $-\sum_{i,j} f(|i - j|)x_i x_j = Q(\la) - (\log 2)\sum_i x_i^2$. Since $\eta_i \in \{0,1\}$, we can rewrite $x_i^2 = \rho_i(1 - \rho_i) + (1 - 2\rho_i)x_i$.

By Property~(\ref{it:rho-variance}) of Section~\ref{sec:prelim}, Lemma~\ref{lem:Yrho}, and the bound $\E[|D| - |D_0|] = O(1)$ from its proof, the first piece sums to $\sum_i \rho_i(1 - \rho_i) = \frac{1}{2}\E|D| = \frac{8t}{\pi^2} + O(1)$. For the second piece, $1 - 2\rho_i$ is nondecreasing from $-1$ to $1$ with total variation $2$, so summation by parts gives $|\sum_i (1 - 2\rho_i)x_i| \le 2\|U\|_\infty$. Substituting these bounds into \eqref{eq:Y-expand} alongside Lemmas~\ref{lem:Yrho} and~\ref{lem:first-var} subtracts $\frac{8t}{\pi^2}\log 2$ from $\frac{8t}{\pi^2}\log(2\pi)$, leaving $B_0 t$ and proving \eqref{eq:basicid}.

For \eqref{eq:height}, define the discrete $\dot{H}^{1/2}$ seminorm squared of a finitely supported sequence $u : \Z \to \R$ by
\begin{equation}\label{eq:SU-def}
 S(u) := \sum_{h=1}^{\infty} \frac{1}{h^2}\sum_{j\in\Z} (u_{j+h} - u_j)^2.
\end{equation}
Because $c_h = -\log(1 - h^{-2}) \ge h^{-2}$ for all $h \ge 2$ and $U_{j+1} - U_j = x_j$, the $h = 1$ term equals $\sum_j x_j^2 = \frac{8t}{\pi^2} + O(1 + \|U\|_\infty)$, so
\begin{equation}\label{eq:SU-upper}
 S(U) \le Q(\la) + \frac{8t}{\pi^2} + C_1(1 + \|U\|_\infty).
\end{equation}
Let $\widehat{u}(\theta) := \sum_{j\in\Z} u_j e^{-ij\theta}$. By Parseval's identity and the Fourier series $\sum_{h=1}^\infty h^{-2}\cos(h\theta) = \frac{\pi^2}{6} - \frac{\pi|\theta|}{2} + \frac{\theta^2}{4}$ on $[-\pi,\pi]$,
\begin{equation}\label{eq:SU-equiv}
 \frac{1}{4}\int_{-\pi}^{\pi} |\theta|\,|\widehat{u}(\theta)|^2\dd\theta
 \le S(u)
 = \frac{1}{2\pi}\int_{-\pi}^{\pi} |\widehat{u}(\theta)|^2\left(\pi|\theta| - \frac{\theta^2}{2}\right)\dd\theta
 \le \frac{1}{2}\int_{-\pi}^{\pi} |\theta|\,|\widehat{u}(\theta)|^2\dd\theta.
\end{equation}

Given any $j \in \Z$ with $U_j \ne 0$, pick $j_0$ with $U_{j_0} = 0$ at distance $r := |j - j_0| \le (2C + 6)t$. Using Fourier inversion, Cauchy--Schwarz, \eqref{eq:SU-equiv}, and $|e^{ir\theta} - 1|^2 \le \min(r^2\theta^2, 4)$, we obtain
\begin{align*}
 |U_j| = |U_j - U_{j_0}|
 &\le \frac{1}{2\pi}\int_{-\pi}^{\pi} |\widehat{U}(\theta)|\,|e^{ir\theta} - 1|\dd\theta \\
 &\le \frac{1}{2\pi}\left(\int_{-\pi}^{\pi} |\theta|\,|\widehat{U}(\theta)|^2\dd\theta\right)^{1/2}
      \left(\int_{-\pi}^{\pi} \frac{|e^{ir\theta} - 1|^2}{|\theta|}\dd\theta\right)^{1/2} \\
 &\le \frac{1}{\pi}\sqrt{S(U)} \left(\int_{|\theta|\le 1/r} r^2|\theta|\dd\theta + \int_{1/r < |\theta| \le \pi} \frac{4}{|\theta|}\dd\theta\right)^{1/2} \\
 &= \frac{1}{\pi}\sqrt{S(U)}\,\bigl(1 + 8\log(\pi r)\bigr)^{1/2}
 \le C_2\sqrt{S(U)\log(2t)}.
\end{align*}
Combining this with \eqref{eq:SU-upper} gives $\|U\|_\infty^2 \le C_3(t + Q(\la) + 1 + \|U\|_\infty)\log(2t)$. Completing the square yields \eqref{eq:height}. Finally, if $I_n(\la) \le C_0 t$, then substituting \eqref{eq:height} into \eqref{eq:basicid} with $W(\la) \ge 0$ forces $Q(\la) = O(t)$, and hence $\|U\|_\infty = O(\sqrt{t\log(2t)})$.
\end{proof}

\begin{lemma}[Side-length bound]\label{lem:sidelength}
For every $C > 0$, there exists $C_0 = C_0(C)$ such that every $\la \vdash n$ with $I_n(\la) \le C\sqrt{n}$ satisfies $\max(\la_1, \la'_1) < C_0\sqrt{n}$.
\end{lemma}

\begin{proof}
Under $\Pl_n$, the first row $\la_1$ has the law of the longest increasing subsequence of a uniform permutation in $S_n$. A union bound over pairs of $k$-element subsets of $\{1,\ldots,n\}$ gives $\Pl_n(\la_1 \ge k) \le \binom{n}{k}/k! \le (e^2 n/k^2)^k$, and $\la'_1$ obeys the same bound by conjugation symmetry. Since $I_n(\la) \le Ct$ implies $\Pl_n(\la) \ge e^{-Ct}$, taking $k = \lceil C_0 t\rceil$ with $(e^2/C_0^2)^{C_0} < e^{-C}$ forces $\max(\la_1, \la'_1) < k$.
\end{proof}

\section{Maximal degrees and Sturmian crystallization}\label{sec:max}

We now construct the single-threshold rounding partition $\la_{\mathrm{rnd}}$, connect $Q(\la)$ to the Sturmian integral $A_h$, and prove Theorem~\ref{thm:max}.

\subsection{The rounding construction}\label{subsec:rounding}

Recall $P_j = -\E[(2t\cos A - j)_+]$ and $P_j^0 = \min(j,0)$ from Section~\ref{sec:prelim}. To construct $\la_{\mathrm{rnd}} \vdash n$, round every $P_j$ down to $\lfloor P_j\rfloor$, and then increment the values with the largest fractional parts $\{P_j\} = P_j - \lfloor P_j\rfloor$ by $1$ until $\sum_{j\in\Z}(P_j^0 - \widehat{P}_j) = n$. Since $P_{-j} = P_j - j$, equal fractional parts come in pairs, and we break ties in favour of the larger index $j$.

\begin{lemma}[Validity of the rounding partition]\label{lem:rnd-valid}
For every $n \ge 1$, the rule above produces an integer sequence $\widehat{P}$ with $\eta_j := \widehat{P}_{j+1} - \widehat{P}_j \in \{0,1\}$ for all $j \in \Z$, matching $\eta^0$ outside $[-\lceil 2t\rceil, \lceil 2t\rceil)$ and defining a partition $\la_{\mathrm{rnd}} \vdash n$ via $\la_r = b_r + r$ (where $b_1 > b_2 > \cdots$ are the sites with $\eta_j = 1$). Its discrepancies satisfy $\|U\|_\infty \le 1$ and $|X_{a,h}| \le 1$ for all $a \in \Z$ and $h \ge 1$.
\end{lemma}

\begin{proof}
By \eqref{eq:area-ref}, $\sum_{j\in\Z} (P_j^0 - P_j) \in [n, n + \frac{1}{8}]$. Rounding every $P_j$ down produces a sum at least $n$, while rounding every $P_j$ up produces a sum at most $n$. Incrementing one nonintegral $\lfloor P_j\rfloor$ to $\lceil P_j\rceil$ lowers $\sum_j (P_j^0 - \widehat{P}_j)$ by $1$. Hence there is a threshold $\tau \in [0,1]$ such that rounding up all $\{P_j\} > \tau$, rounding down all $\{P_j\} < \tau$, and breaking ties $\{P_j\} = \tau$ arbitrarily hits $\sum_j (P_j^0 - \widehat{P}_j) = n$ exactly.

Set $u_j := \widehat{P}_j - P_j \in [-\tau, 1 - \tau]$, so $u_{j+1} - u_j \in [-1, 1]$. Outside $[-\lceil 2t\rceil, \lceil 2t\rceil)$, both $P_j$ and $P_{j+1}$ are integers matching $P_j^0$ and $P_{j+1}^0$, so $\widehat{P}_{j+1} - \widehat{P}_j = \eta_j^0$. Inside $[-\lceil 2t\rceil, \lceil 2t\rceil)$, Property~(\ref{it:rho-support}) of Section~\ref{sec:prelim} gives $0 < \rho_j < 1$, so the integer $\widehat{P}_{j+1} - \widehat{P}_j = \rho_j + (u_{j+1} - u_j)$ lies strictly in $(-1, 2)$, hence in $\{0,1\}$ even on ties. Therefore $\eta_j := \widehat{P}_{j+1} - \widehat{P}_j$ is a valid Maya configuration matching $\eta^0$ outside $[-\lceil 2t\rceil, \lceil 2t\rceil)$, of zero net charge, cumulative discrepancy $U_j = u_j$, and size $n$ by \eqref{eq:area-exact}. Thus $\|U\|_\infty \le 1$ and $|X_{a,h}| = |u_{a+h} - u_a| \le 1$.
\end{proof}

\begin{example}[Exactness at $n = 6$ and non-optimality at $n = 15$]\label{ex:rnd-small}
At $n = 6$ ($2t \simeq 4.899$), $P_j$ is nonintegral precisely on $\{-4, \ldots, 4\}$, where the floor sum $\sum_j(P_j^0 - \lfloor P_j\rfloor)$ equals $12$. Incrementing the six indices with largest fractional parts---$j = \pm 1$ ($\{P_j\} \simeq 0.908$), $j = \pm 4$ ($0.883$), and $j = \pm 3$ ($0.638$)---yields $\widehat{P} = (\ldots, -5, -4, -3, -3, -2, -2, -1, -1, 0, 0, \ldots)$ across $j = -5, \ldots, 4$. Its first difference is the alternating configuration of Example~\ref{ex:staircase}, giving $\la_{\mathrm{rnd}}(6) = (3,2,1)$ with $f^{\la_{\mathrm{rnd}}(6)} = 16 = M_6$.

At finite $n$, however, $\la_{\mathrm{rnd}}$ targets the leading asymptotic and need not hit the finite-$n$ optimum. For example, at $n = 15$ the rounding rule gives $\la_{\mathrm{rnd}}(15) = (5,4,2,2,1,1)$ with $f^{\la_{\mathrm{rnd}}(15)} = 243{,}243$, whereas the unique maximizer is the staircase $(5,4,3,2,1)$ with $M_{15} = 292{,}864$.
\end{example}

\subsection{Discrepancy sums and Sturmian uniqueness}

For any real $m$, put $q(m) := \{m\}(1 - \{m\})$ and $s(m) := 1 - 2\{m\}$. Writing $N - m = (N - \lfloor m\rfloor) - \{m\}$ and squaring yields, for every integer $N$,
\begin{equation}\label{eq:integer}
 (N - m)^2 = q(m) + s(m)(N - m) + (N - \lfloor m\rfloor)(N - \lfloor m\rfloor - 1).
\end{equation}
The final term is a product of two consecutive integers: it is always nonnegative, and vanishes precisely when $N \in \{\lfloor m\rfloor, \lceil m\rceil\}$. Write $m_{a,h} := P_{a+h} - P_a = \int_a^{a+h} p(y/t)\dd y$ and $N_{a,h} := \sum_{a\le i < a+h} \eta_i(\la)$, so that $X_{a,h} = N_{a,h} - m_{a,h}$.

\begin{lemma}[Discrepancy sums]\label{lem:disc}
Let $2 \le J \le t$, and set $A_h := \int_{-2}^2 q(hp(x))\dd x$.
\begin{enumerate}
\item For every integer $h \ge 2$, $A_h = \frac{8h^2}{\pi^2} - \frac{4h}{\pi}\cot\frac{\pi}{2h}$, and
\begin{equation}\label{eq:ref}
 \sum_{h=2}^{J} c_h \sum_{a\in\Z} q(m_{a,h}) = t\sum_{h=2}^{\infty} c_h A_h + O\bigl(J + t/J\bigr).
\end{equation}
\item Uniformly over all $\la \vdash n$ with $\max(\la_1, \la'_1) \le Ct$ and $Q(\la) = O(t)$,
\begin{equation}\label{eq:linear}
 \left|\sum_{h=2}^{J} c_h \sum_{a\in\Z} s(m_{a,h}) X_{a,h}\right| \le C'\sqrt{tJ}\,\log(2t).
\end{equation}
If moreover $\|U\|_\infty \le 1$, then the left-hand side of \eqref{eq:linear} is $O(J)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), substitute $x = 2\cos(\pi u)$ with $u \in [0,1]$, so that $p(x) = u$ and $\dd x = -2\pi\sin(\pi u)\dd u$. Splitting $[0,1]$ into the $h$ subintervals $[k/h, (k+1)/h]$ ($0 \le k \le h - 1$) and writing $v := hu - k \in [0,1]$ gives
\[
 A_h = \sum_{k=0}^{h-1} \frac{2\pi}{h}\int_0^1 v(1 - v)\sin\!\left(\frac{\pi(k + v)}{h}\right)\dd v.
\]
Two integrations by parts yield, for real $\alpha$ and $\beta \ne 0$,
\[
 \int_0^1 v(1 - v)\sin(\alpha + \beta v)\dd v
 = -\frac{1}{\beta^2}\bigl(\sin(\alpha + \beta) + \sin\alpha\bigr) + \frac{2}{\beta^3}\bigl(\cos\alpha - \cos(\alpha + \beta)\bigr).
\]
Set $\alpha = \pi k/h$ and $\beta = \pi/h$, multiply by $2\pi/h$, and sum over $k = 0, \ldots, h - 1$. The cosine terms telescope to $\frac{4h^2}{\pi^2}(\cos 0 - \cos\pi) = \frac{8h^2}{\pi^2}$, while the sine terms sum to $-\frac{4h}{\pi}\sum_{k=1}^{h-1}\sin(\pi k/h) = -\frac{4h}{\pi}\cot\frac{\pi}{2h}$.

To prove \eqref{eq:ref}, observe that $q'(u) = 1 - 2u \in [-1,1]$ on $(0,1)$, so $q$ is $1$-Lipschitz. Since $p$ is nonincreasing, we have $hp((a+h)/t) \le m_{a,h} \le hp(a/t)$, and therefore
\[
 \sum_{a\in\Z} \bigl|q(m_{a,h}) - q(hp(a/t))\bigr| \le h\sum_{a\in\Z}\bigl(p(a/t) - p((a+h)/t)\bigr) = h^2.
\]
Next, consider the function $g_h(x) := q(hp(x))$, which vanishes outside $[-2,2]$ and takes values in $[0, 1/4]$. On each of the $h$ intervals where $hp(x)$ traverses $[k, k+1]$, $g_h$ rises monotonically from $0$ to $1/4$ and falls back to $0$, contributing variation $1/2$. Thus $\TV(g_h) = h/2$, so comparing the Riemann sum with the integral gives
\[
 \left|\sum_{a\in\Z} q(hp(a/t)) - tA_h\right| \le \TV(g_h) = \frac{h}{2}.
\]
Multiplying both errors by $c_h = O(h^{-2})$ and summing over $2 \le h \le J$ yields total error $O(J)$. Since $A_h \le 1$, the omitted tail satisfies
\[
 t\sum_{h > J} c_h A_h \le t\sum_{h > J} c_h = t\log\!\left(\frac{J+1}{J}\right) = O(t/J),
\]
establishing \eqref{eq:ref}.

For (2), expand $X_{a,h} = \sum_{a\le i<a+h} x_i$ and reverse the order of summation to obtain $\sum_{i\in\Z} b_i x_i$, where
\[
 b_i := \sum_{h=2}^{J} c_h \sum_{a=i-h+1}^{i} s(m_{a,h})
\]
on a fixed interval $I_0$ of length $O(t)$ containing $\operatorname{supp}(x)$, and $b_i := 0$ outside $I_0$. Since $|s| \le 1$ and $hc_h = O(h^{-1})$, we have
\[
 \|b\|_\infty \le \sum_{h=2}^{J} h c_h = O(\log(2J)).
\]
To bound $\TV(b)$, fix $h \ge 2$. As $a$ increases, $m_{a,h}$ decreases strictly from $h$ to $0$. Across each unit interval $(k-1, k)$ ($1 \le k \le h$), $s(m) = 1 - 2\{m\}$ increases continuously by $2$, and at each integer $k$ it drops by $2$. Hence $\sum_{a\in\Z} |s(m_{a+1,h}) - s(m_{a,h})| \le 4h$. Summing over the $h$ shifts $a \in \{i - h + 1, \ldots, i\}$, weighting by $c_h$, and including the two cutoff jumps at $\partial I_0$ gives
\[
 \TV(b) \le 4\sum_{h=2}^{J} h^2 c_h + 2\|b\|_\infty = O(J).
\]

If $\|U\|_\infty \le 1$, summation by parts immediately yields $|\sum_i b_i x_i| \le \|U\|_\infty\TV(b) = O(J)$. In general, we estimate $S(b)$ from \eqref{eq:SU-def}. For $1 \le r \le t$, we use $\sum_i |b_{i+r} - b_i| \le r\TV(b) = O(rJ)$ together with $|b_{i+r} - b_i| \le 2\|b\|_\infty = O(\log(2J))$, obtaining
\[
 \sum_{r=1}^{\lfloor t\rfloor} \frac{1}{r^2}\sum_{i\in\Z} (b_{i+r} - b_i)^2
 \lesssim J\log(2J)\sum_{r=1}^{\lfloor t\rfloor}\frac{1}{r}
 = O\bigl(J\log(2J)\log(2t)\bigr).
\]
For $r > t$, the support bound $|\operatorname{supp}(b)| = O(t)$ gives
\[
 \sum_{r > t} \frac{1}{r^2}\sum_{i\in\Z} (b_{i+r} - b_i)^2
 \lesssim t\|b\|_\infty^2 \sum_{r > t} \frac{1}{r^2}
 = O\bigl(\log^2(2J)\bigr).
\]
Hence $S(b) = O(J\log^2(2t))$. By Parseval's identity, $|e^{-i\theta} - 1| \le |\theta|$, Cauchy--Schwarz, and \eqref{eq:SU-equiv},
\begin{align*}
 \left|\sum_{i\in\Z} b_i x_i\right|
 &= \left|\frac{1}{2\pi}\int_{-\pi}^{\pi} \widehat{b}(\theta)\,\overline{\widehat{U}(\theta)}\,(e^{-i\theta} - 1)\dd\theta\right| \\
 &\le \frac{2}{\pi}\sqrt{S(b) S(U)}
 \le C'\sqrt{tJ}\,\log(2t),
\end{align*}
since $Q(\la) = O(t)$ implies $S(U) = O(t)$ by \eqref{eq:SU-upper} and \eqref{eq:height}.
\end{proof}

Before proving Theorem~\ref{thm:max}, we isolate the uniqueness of Sturmian measures at irrational density.

\begin{lemma}[Characterization of Sturmian laws]\label{lem:sturm-unique}
Let $p \in (0,1)$ be irrational. Then $\Sturm_p$ is the unique shift-invariant probability measure $\sigma$ on $\{0,1\}^\Z$ such that, for every $r \in \Z$ and every integer $h \ge 1$,
\begin{equation}\label{eq:two-val}
 \sigma\Bigl(\sum_{i=r}^{r+h-1} \eta_i \in \bigl\{\lfloor hp\rfloor,\, \lceil hp\rceil\bigr\}\Bigr) = 1.
\end{equation}
\end{lemma}

\begin{proof}
Let $\eta \in \{0,1\}^\Z$ satisfy the event in \eqref{eq:two-val} for all $r \in \Z$ and $h \ge 1$. Define $N_0 := 0$, $N_{j+1} - N_j := \eta_j$, and $\alpha_j := N_j - jp$. Since $hp \notin \Z$, the condition $N_{r+h} - N_r \in \{\lfloor hp\rfloor, \lceil hp\rceil\}$ is equivalent to $|\alpha_{r+h} - \alpha_r| < 1$, and thus $|\alpha_j - \alpha_r| < 1$ for all $j, r \in \Z$.

Set $\beta := \sup_{j\in\Z} \alpha_j$. Then $jp + (\beta - 1) \le N_j \le jp + \beta$ for every $j \in \Z$, forcing $N_j = \lfloor jp + \beta\rfloor$ whenever $jp + \beta \notin \Z$. By irrationality of $p$, at most one index $j_0 \in \Z$ satisfies $j_0 p + \beta \in \Z$. Putting $\Theta := \beta \bmod 1 \in [0,1)$, we obtain
\[
 \eta_j = \lfloor (j+1)p + \Theta\rfloor - \lfloor jp + \Theta\rfloor \qquad \text{for all } j \notin \{j_0 - 1, j_0\}.
\]
Shifting $\eta$ by $1$ advances $\Theta$ to $(\Theta + p) \bmod 1$. Because $p$ is irrational, this circle rotation is uniquely ergodic: its sole invariant probability measure is Lebesgue measure on $[0,1)$, which assigns measure $0$ to the countable set $\{\Theta : jp + \Theta \in \Z \text{ for some } j \in \Z\}$. Hence $\sigma = \Sturm_p$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:max}}

\begin{proof}[Proof of Theorem~\ref{thm:max}]
We split the proof into three steps.

\medskip
\noindent\emph{Step 1: Energy of the rounding partition.}
By Lemma~\ref{lem:rnd-valid}, the partition $\la_{\mathrm{rnd}} \vdash n$ satisfies $\|U\|_\infty \le 1$, $|X_{a,h}| \le 1$, and $W(\la_{\mathrm{rnd}}) = 0$. Choose $J := \lfloor\sqrt{t}\rfloor$.

For $2 \le h \le J$, the bound $|X_{a,h}| \le 1$ forces the integer residual $(N_{a,h} - \lfloor m_{a,h}\rfloor)(N_{a,h} - \lfloor m_{a,h}\rfloor - 1)$ in \eqref{eq:integer} to vanish unless $m_{a,h} \in \Z$ and $X_{a,h} = -1$, in which case the residual equals $2$. Outside $m_{a,h} \in (0, h)$, both $\eta$ and $\rho$ agree with $\eta^0$ across $[a, a+h)$, so $X_{a,h} = 0$. Inside $(0, h)$, the quantity $m_{a,h}$ decreases strictly with $a$ and therefore hits at most $h - 1$ integers. Summing over $2 \le h \le J$, the total integer residual is at most $2\sum_{h=2}^J (h - 1)c_h = O(\log(2J))$.

For $h > J$, an interval $[a, a+h)$ can have $X_{a,h} \ne 0$ only if at least one of its endpoints lies in $[-\lceil 2t\rceil, \lceil 2t\rceil)$. For each $h$, there are $O(t)$ such intervals, each with $X_{a,h}^2 \le 1$, so the tail $h > J$ contributes $O(t\sum_{h>J} c_h) = O(t/J)$. Combining Proposition~\ref{prop:basic} with Lemma~\ref{lem:disc} gives
\[
 I_n(\la_{\mathrm{rnd}}) = B_0 t + t\sum_{h=2}^{\infty} c_h A_h + O(\sqrt{t}) = 2\dmax t + O(n^{1/4}).
\]
This proves part~(1) and establishes the lower bound $\log M_n \ge \frac{1}{2}\log(n!) - \dmax\sqrt{n} - O(n^{1/4})$.

\medskip
\noindent\emph{Step 2: Global lower bound on $I_n$.}
Let $\la \vdash n$ satisfy $I_n(\la) \le 2\dmax t + o(t)$. By Lemma~\ref{lem:sidelength} and Proposition~\ref{prop:basic}, we have $\max(\la_1, \la'_1) \le Ct$, $Q(\la) = O(t)$, and $\|U\|_\infty = O(\sqrt{t\log(2t)})$. For any $2 \le J \le t$, dropping $W(\la) \ge 0$ and all terms $h > J$ in $Q(\la)$, and substituting \eqref{eq:integer} and Lemma~\ref{lem:disc}, gives
\begin{equation}\label{eq:lower-with-err}
 I_n(\la) \ge 2\dmax t + \sum_{h=2}^{J} c_h \sum_{a\in\Z} (N_{a,h} - \lfloor m_{a,h}\rfloor)(N_{a,h} - \lfloor m_{a,h}\rfloor - 1) - O\bigl(J + t/J + \sqrt{tJ}\log(2t)\bigr).
\end{equation}
Discarding the nonnegative double sum and taking $J = \lfloor t^{1/3}\rfloor$ yields $I_n(\la) \ge 2\dmax t - O(t^{2/3}\log(2t))$, or equivalently $\log M_n \le \frac{1}{2}\log(n!) - \dmax\sqrt{n} + O(n^{1/3}\log n)$.

\medskip
\noindent\emph{Step 3: Sturmian crystallization and hook counts.}
Let $\la^{(n)} \vdash n$ satisfy $I_n(\la^{(n)}) = 2\dmax t + o(t)$. Retaining any fixed lag $h \ge 2$ in \eqref{eq:lower-with-err} with $J = \lfloor t^{1/3}\rfloor$ forces
\begin{equation}\label{eq:res-small}
 \sum_{a\in\Z} \bigl(N_{a,h}(\la^{(n)}) - \lfloor m_{a,h}\rfloor\bigr)\bigl(N_{a,h}(\la^{(n)}) - \lfloor m_{a,h}\rfloor - 1\bigr) = o(t),
\end{equation}
whereas $N_{a,1} \in \{0,1\}$ holds identically. Fix $h \ge 1$ and $\kappa, \delta \in (0,1)$. Because $p'(x) = -(\pi\sqrt{4 - x^2})^{-1}$ is bounded on $[-2 + \kappa, 2 - \kappa]$, we have $m_{a,h} = hp(a/t) + O_\kappa(h^2/t)$ for $a \in [-(2-\kappa)t, (2-\kappa)t - h]$. For sufficiently large $t$, whenever $\operatorname{dist}(hp(a/t), \Z) > \delta$, the integers $\lfloor m_{a,h}\rfloor$ and $\lfloor hp(a/t)\rfloor$ coincide. By \eqref{eq:res-small}, all but $o(t)$ sites $a \in [-(2-\kappa)t, (2-\kappa)t]$ with $\operatorname{dist}(hp(a/t), \Z) > \delta$ therefore obey $N_{a,h}(\la^{(n)}) \in \{\lfloor hp(a/t)\rfloor, \lceil hp(a/t)\rceil\}$. Outside $[-\lceil 2t\rceil, \lceil 2t\rceil)$, Lemma~\ref{lem:first-var} shows that at most $2\|U\|_\infty = o(t)$ sites differ from $\eta^0$.

Fix $C_1 \ge 2$ and put $I := [-C_1, C_1]$. Draw $a \sim \mathrm{Unif}(It \cap \Z)$, and let $\mu_n$ be the law of $(a/t, (\eta_{a+j}(\la^{(n)}))_{j\in\Z})$ on the compact space $I \times \{0,1\}^\Z$. Any subsequential weak limit $\mu$ has uniform first marginal on $I$ and disintegrates as $\mu = (2C_1)^{-1}\dd x\,\sigma_x$. Shifting $a$ by $1$ shifts $a/t$ by $1/t \to 0$, so $\sigma_x$ is shift-invariant for almost every $x$.

For fixed $r \in \Z$ and $\kappa > 0$, the open sets
\[
 \{(x,\omega) : x > 2 + \kappa,\; \omega_r = 1\}
 \qquad\text{and}\qquad
 \{(x,\omega) : x < -2 - \kappa,\; \omega_r = 0\}
\]
have $\mu_n$-measure $o(1)$, hence $\mu$-measure $0$. Taking countable unions over $r \in \Z$ and rational $\kappa > 0$ gives $\sigma_x = \delta_{\mathbf{0}} = \Sturm_0$ for a.e.\ $x > 2$ and $\sigma_x = \delta_{\mathbf{1}} = \Sturm_1$ for a.e.\ $x < -2$. Likewise, for fixed $r \in \Z$, $h \ge 1$, and $\kappa, \delta \in (0,1)$, shifting $a$ by $r$ shows that the open set
\[
 \bigl\{(x,\omega) : |x| < 2 - \kappa,\; \operatorname{dist}(hp(x), \Z) > \delta,\; N_{r,h}(\omega) \notin \{\lfloor hp(x)\rfloor, \lceil hp(x)\rceil\}\bigr\}
\]
has $\mu_n$-measure $o(1)$ by \eqref{eq:res-small}, hence $\mu$-measure $0$. Taking countable unions over $r, h$ and rational $\kappa, \delta$ shows that for a.e.\ $x \in (-2,2)$, $p(x)$ is irrational and $\sigma_x$ satisfies \eqref{eq:two-val} for all $r, h$. By Lemma~\ref{lem:sturm-unique}, $\sigma_x = \Sturm_{p(x)}$ for a.e.\ $x \in I$. Since every subsequential limit coincides with $(2C_1)^{-1}\dd x\,\Sturm_{p(x)}$, the full sequence converges, proving part~(2).

For part~(3), by \eqref{eq:hook-maya} a box of hook length $k$ corresponds to a site $a \in \Z$ with $\eta_a = 0$ and $\eta_{a+k} = 1$. Sites outside $[-2t, 2t]$ contribute $o(t)$, while inside $[-2t, 2t]$ part~(2) gives the asymptotic count $t\int_{-2}^2 \Prb_{\Sturm_{p(x)}}(\eta_0 = 0, \eta_k = 1)\dd x$. Under $\Sturm_p$, writing $u = \{jp + \Theta\} \in [0,1)$ yields $\eta_j = 1$ if and only if $u \in [1 - p, 1)$. Thus $\{\eta_0 = 0, \eta_k = 1\}$ occurs precisely when $\Theta \in [0, 1 - p) \cap ([1 - p, 1) - kp)$ on $\R/\Z$. Set $\delta := \operatorname{dist}(kp, \Z) \in [0, 1/2]$. The overlap of an arc of length $p$ on $\R/\Z$ with its translate by $\delta$ has Lebesgue measure $\max(p - \delta, 2p - 1, 0)$, so the remaining measure is
\[
 \Prb_{\Sturm_p}(\eta_0 = 0, \eta_k = 1) = p - \max(p - \delta, 2p - 1, 0) = \min(p, 1 - p, \delta).
\]
At $k = 1$, this gives the removable-corner density $\min(p, 1 - p)$, whose integral is
\[
 \int_{-2}^{2} \min\bigl(p(x), 1 - p(x)\bigr)\dd x = 2\int_0^2 \frac{1}{\pi}\arccos\!\left(\frac{x}{2}\right)\dd x = \frac{4}{\pi}\int_0^{\pi/2}\theta\sin\theta\dd\theta = \frac{4}{\pi}. \qedhere
\]
\end{proof}

\begin{remark}[A rapidly converging zeta series for $2\dmax$]\label{rem:zeta}
Expanding $\frac{\pi}{2}z\cot\frac{\pi z}{2} = 1 - 2\sum_{j=1}^\infty \frac{\zeta(2j)}{4^j} z^{2j}$ for $|z| < 2$ at $z = 1/h$ ($h \ge 2$) and using $\zeta(2) = \pi^2/6$ yields $A_h = \frac{2}{3} + \frac{16}{\pi^2}\sum_{j=2}^\infty \frac{\zeta(2j)}{4^j h^{2j-2}}$. Multiplying by $c_h = \sum_{k=1}^\infty \frac{1}{k h^{2k}}$, using $\sum_{h=2}^\infty c_h = \log 2$, and applying Tonelli's theorem gives
\begin{equation}\label{eq:d-zeta}
 2\dmax = \frac{8}{\pi^2}\log\pi + \frac{2}{3}\log 2 + \frac{16}{\pi^2}\sum_{j=2}^{\infty}\frac{\zeta(2j)}{4^j}\sum_{k=1}^{\infty}\frac{\zeta(2k + 2j - 2) - 1}{k}.
\end{equation}
Since $\zeta(s) - 1 \le 2^{-s}(1 + \frac{2}{s-1})$ for $s > 1$, truncating \eqref{eq:d-zeta} at $j \le 23$ and $k \le 59$ achieves absolute error below $10^{-28}$ and certifies $\dmax = 0.7003423461344487\ldots$.
\end{remark}

\section{Typical diagrams and the almost-sure entropy law}\label{sec:typical}

To prove Theorem~\ref{thm:typical}, we Poissonize the rank so that the Maya configuration becomes the discrete Bessel determinantal point process, evaluate its expected energy via exact Fourier identities, and deduce a summable tail bound from Pemantle and Peres's concentration theorem for strong Rayleigh measures.

Recall the \emph{Bessel functions of the first kind} $J_k(2t)$, defined by $e^{t(w - w^{-1})} = \sum_{k\in\Z} J_k(2t) w^k$ ($w \in \mathbb{C}\setminus\{0\}$), or equivalently $J_k(2t) = \frac{1}{2\pi}\int_{-\pi}^\pi e^{2it\sin\theta - ik\theta}\dd\theta$. By Borodin, Okounkov, and Olshanski~\cite[Theorem~2]{BOO00} (see also~\cite{Joh01}), if we sample $N \sim \mathrm{Pois}(t^2)$ ($t > 0$) and $\Lambda \sim \Pl_N$, then $(\eta_i(\Lambda))_{i\in\Z}$ is a determinantal point process on $\Z$ with real orthogonal projection kernel
\begin{equation}\label{eq:kernel}
 P_t(i,j) := \sum_{k=1}^{\infty} J_{i+k}(2t) J_{j+k}(2t) = t\,\frac{J_i(2t)J_{j+1}(2t) - J_{i+1}(2t)J_j(2t)}{i - j} \qquad (i \ne j).
\end{equation}
In operator form, let $\mathcal{S}$ be the right shift on $\ell^2(\Z)$ ($(\mathcal{S}v)_i = v_{i-1}$), let $P_-$ be the projection onto $\Z_{<0}$, and put $\mathcal{U}_t := \exp(t(\mathcal{S} - \mathcal{S}^{-1}))$. Then $(\mathcal{U}_t)_{a,b} = J_{a-b}(2t)$ and $P_t = \mathcal{U}_t P_- \mathcal{U}_{-t}$. Write $\E_t$ and $\Prb_t$ for expectation and probability under this Poissonized law, and extend \eqref{eq:Yv} to arbitrary partitions by
\[
 Y_t(\la) := t^2 - 2|\la|\log t + 2\sum_{i>j} f(i - j)\eta_i(\la)\bigl(1 - \eta_j(\la)\bigr),
\]
so that $Y_t(\la) - I_n(\la) = O(\ell_t)$ whenever $|\la| = n = t^2$.

\subsection{The discrete sine formula and the mean \texorpdfstring{$\E_t Y_t$}{E[Yt]}}

\begin{lemma}[Discrete sine interval variance]\label{lem:Sh}
For every integer $h \ge 1$, $S_h := \int_{-2}^2 v_h(\sine_{p(x)})\dd x = \frac{8}{\pi^2}\sum_{k=1}^h \frac{1}{2k - 1}$, and hence $B_0 + \sum_{h=2}^\infty c_h S_h = H$, where $H$ is given by \eqref{eq:H-formula}.
\end{lemma}

\begin{proof}
For any stationary binary law of mean $p$, expanding $v_h = \sum_{0\le i,j<h} \Cov(\eta_i, \eta_j)$ yields $v_h - v_{h-1} = \Cov(\eta_0, \eta_0) + 2\sum_{j=1}^{h-1}\Cov(\eta_0, \eta_j)$ (with $v_0 := 0$). Under $\sine_p$, we have $\Cov(\eta_0,\eta_0) = p(1-p)$ and $\Cov(\eta_0,\eta_j) = -K_p(0,j)^2 = -\frac{\sin^2(\pi pj)}{\pi^2 j^2}$ for $j \ge 1$.

Substituting $x = 2\cos(\pi p)$ ($p \in [0,1]$, $\dd x = -2\pi\sin(\pi p)\dd p$) gives $\int_{-2}^2 p(1-p)\dd x = 2\pi\int_0^1 p(1-p)\sin(\pi p)\dd p = \frac{8}{\pi^2}$. For $j \ge 1$, writing $2\sin^2(\pi pj)\sin(\pi p) = \sin(\pi p) - \frac{1}{2}\sin(\pi(2j+1)p) + \frac{1}{2}\sin(\pi(2j-1)p)$ and using $\int_0^1 \sin(\pi mp)\dd p = \frac{2}{\pi m}$ for odd $m$, we find
\[
 \int_{-2}^{2} \bigl(-2K_p(0,j)^2\bigr)\dd x
 = -\frac{4}{\pi^2 j^2}\left(1 - \frac{1}{2(2j+1)} + \frac{1}{2(2j-1)}\right)
 = -\frac{8}{\pi^2}\left(\frac{1}{2j-1} - \frac{1}{2j+1}\right).
\]
Summing $j = 1, \ldots, h - 1$ telescopes to $S_h - S_{h-1} = \frac{8}{\pi^2(2h-1)}$, proving the formula for $S_h$. Multiplying by $c_h$, interchanging positive sums, and using $\sum_{h=k}^\infty c_h = \log\frac{k}{k-1}$ for $k \ge 2$ yields
\begin{align*}
 \sum_{h=2}^{\infty} c_h \sum_{k=1}^{h}\frac{1}{2k-1}
 &= \sum_{h=2}^{\infty} c_h + \sum_{k=2}^{\infty}\frac{\log k - \log(k-1)}{2k-1} \\
 &= \log 2 + \sum_{k=2}^{\infty}\log k\left(\frac{1}{2k-1} - \frac{1}{2k+1}\right)
 = \log 2 + 2\sum_{k=2}^{\infty}\frac{\log k}{4k^2 - 1}.
\end{align*}
Multiplying by $8/\pi^2$ and adding $B_0 = \frac{8}{\pi^2}\log\pi$ recovers \eqref{eq:H-formula}.
\end{proof}

Figure~\ref{fig:Ah-Sh} compares $S_h$ with the Sturmian sequence $A_h$ of Lemma~\ref{lem:disc}, illustrating the divergence between bounded rounding variance and logarithmic determinantal fluctuations.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.38cm,y=2.05cm]
  \draw[black!85,line width=0.55pt] (1.2,0) -- (20.8,0);
  \draw[black!85,line width=0.55pt] (1.2,0) -- (1.2,2.18);
  \foreach \h in {2,5,10,15,20}{
    \draw[black!75,line width=0.45pt] (\h,0) -- (\h,-0.04);
    \node[font=\footnotesize,anchor=north] at (\h,-0.05) {$\h$};
  }
  \node[font=\footnotesize] at (11,-0.32) {$h$};
  \foreach \v in {0,0.5,1.0,1.5,2.0}{
    \draw[black!75,line width=0.45pt] (1.2,\v) -- (0.95,\v);
    \node[font=\footnotesize,anchor=east] at (0.88,\v) {$\v$};
  }
  \draw[black!45,dotted,line width=0.55pt] (1.2,0.6667) -- (20.8,0.6667);
  \node[font=\scriptsize,black!75,anchor=north east] at (20.7,0.64) {$2/3$};

  \draw[black!85,densely dashed,line width=0.7pt]
    (2,1.0808)--(3,1.2429)--(4,1.3587)--(5,1.4487)--(6,1.5224)--(7,1.5848)--(8,1.6388)--(9,1.6865)
    --(10,1.7292)--(11,1.7678)--(12,1.8030)--(13,1.8354)--(14,1.8654)--(15,1.8934)--(16,1.9195)
    --(17,1.9441)--(18,1.9673)--(19,1.9892)--(20,2.0099);
  \foreach \h/\y in {2/1.0808,3/1.2429,4/1.3587,5/1.4487,6/1.5224,7/1.5848,8/1.6388,9/1.6865,10/1.7292,11/1.7678,12/1.8030,13/1.8354,14/1.8654,15/1.8934,16/1.9195,17/1.9441,18/1.9673,19/1.9892,20/2.0099}{
    \fill[white] (\h,\y) circle (1.7pt);
    \draw[black!85,line width=0.55pt] (\h,\y) circle (1.7pt);
  }

  \draw[black,line width=0.75pt]
    (2,0.6958)--(3,0.6792)--(4,0.6736)--(5,0.6711)--(6,0.6697)--(7,0.6689)--(8,0.6684)--(9,0.6680)
    --(10,0.6678)--(11,0.6676)--(12,0.6674)--(13,0.6673)--(14,0.6672)--(15,0.6672)--(16,0.6671)
    --(17,0.6670)--(18,0.6670)--(19,0.6670)--(20,0.6669);
  \foreach \h/\y in {2/0.6958,3/0.6792,4/0.6736,5/0.6711,6/0.6697,7/0.6689,8/0.6684,9/0.6680,10/0.6678,11/0.6676,12/0.6674,13/0.6673,14/0.6672,15/0.6672,16/0.6671,17/0.6670,18/0.6670,19/0.6670,20/0.6669}{
    \fill[black] (\h,\y) circle (1.6pt);
  }

  \node[font=\footnotesize,anchor=south east] at (20.1,2.04) {$S_h$};
  \node[font=\footnotesize,anchor=south east] at (20.1,0.70) {$A_h$};
\end{tikzpicture}
\caption{The integrated interval variances $A_h = \frac{8h^2}{\pi^2} - \frac{4h}{\pi}\cot\frac{\pi}{2h}$ (Sturmian, converging rapidly to $2/3$) and $S_h = \frac{8}{\pi^2}\sum_{k=1}^h \frac{1}{2k-1}$ (discrete sine, growing logarithmically) for $2 \le h \le 20$. Weighting their difference by $c_h = \log\frac{h^2}{h^2-1}$ gives $H - 2\dmax = \sum_{h=2}^\infty c_h(S_h - A_h)$.}
\label{fig:Ah-Sh}
\end{figure}

Shifting the contour in $J_k(2t) = \frac{1}{2\pi}\int_{-\pi}^\pi e^{2it\sin\theta - ik\theta}\dd\theta$ to $\operatorname{Im}\theta = -v$ ($v > 0$) and using $J_{-k} = (-1)^k J_k$ gives $|J_k(2t)| \le \exp(2t\sinh v - |k|v)$. For $|k| > 2t$, setting $v := c_0\min(1, \sqrt{(|k|-2t)/t})$ with small $c_0 > 0$ gives the exponential tail
\begin{equation}\label{eq:bessel-exp}
 |J_k(2t)| \le \exp\!\Bigl(-c_1\min\bigl(|k| - 2t,\; (|k| - 2t)^{3/2} t^{-1/2}\bigr)\Bigr).
\end{equation}

\begin{lemma}[Poissonized mean and profile comparison]\label{lem:mean}
For every $t > 0$, we have $\E_t Y_t = Ht + O(\ell_t^2)$, and there is an absolute constant $C$ such that the Poissonized mean profile $m_i := P_t(i,i)$ satisfies
\begin{equation}\label{eq:m-rho-cum}
 \sup_{j\in\Z}\left|\sum_{i<j}(m_i - \rho_i)\right| \le C.
\end{equation}
\end{lemma}

\begin{proof}
For $0 < t \le 1$, both claims follow directly from $|\Lambda| \sim \mathrm{Pois}(t^2)$ and Step~3 below. Assume now that $t \ge 1$.

Let $X$ be the symmetric integer random variable with $\Prb(X = r) = J_r(2t)^2$, so that $m_i := P_t(i,i) = \sum_{r>i} J_r(2t)^2 = \Prb(X > i)$. Let $X'$ be an independent copy of $X$ and put $D := X - X'$. Because the process is determinantal, we have $\E_t[\eta_{i+h}(1-\eta_i)] = m_{i+h}(1-m_i) + P_t(i+h,i)^2$. Setting $C_h := \sum_{i\in\Z} P_t(i+h,i)^2$ and using $\sum_{i\in\Z} m_{i+h}(1-m_i) = \frac{1}{2}\E[(|D|-h)_+]$ splits $\E_t Y_t$ as
\begin{equation}\label{eq:EtY-split}
 \E_t Y_t = \left(t^2 - 2\E_t|\la|\log t + \E\sum_{1\le h < |D|}(|D| - h)\log h\right) + 2\sum_{h=1}^{\infty} C_h \log h.
\end{equation}

\medskip
\noindent\emph{Step 1: Two Fourier identities.} Put $a := 4t|\sin(u/2)|$ for $u \in \R$. We show that
\begin{equation}\label{eq:four}
 \E e^{iuX} = J_0(a), \qquad
 2\sum_{h=1}^{\infty}\bigl(1 - \cos(hu)\bigr) C_h = \sum_{k=1}^{\infty} k J_k(a)^2 = \frac{a}{\pi} + O(1).
\end{equation}
For the first identity, Parseval's theorem applied to $e^{2it\sin x} = \sum_r J_r(2t)e^{irx}$ and its translate by $u$ gives
\[
 \E e^{iuX} = \frac{1}{2\pi}\int_0^{2\pi} e^{2it(\sin x - \sin(x-u))}\dd x = \frac{1}{2\pi}\int_0^{2\pi} e^{ia\cos(x-u/2)}\dd x = J_0(a).
\]

For the second identity, define the diagonal unitary operator $(M_u)_{j,j} := e^{iuj}$. Because $P_t = \mathcal{U}_t P_- \mathcal{U}_{-t}$ is real symmetric and $M_u$ commutes with $P_-$,
\[
 2\sum_{h=1}^{\infty}\bigl(1 - \cos(hu)\bigr)C_h
 = \tfrac{1}{2}\|[P_t, M_u]\|_{\HS}^2
 = \tfrac{1}{2}\|[P_-, \mathcal{U}_{-t} M_u \mathcal{U}_t]\|_{\HS}^2
 = \sum_{i < 0 \le j} \bigl|(\mathcal{U}_{-t} M_u \mathcal{U}_t)_{i,j}\bigr|^2.
\]
Assume $u \ne 0$. Using $M_{-u}\mathcal{S} M_u = e^{-iu}\mathcal{S}$ and $1 - e^{-iu} = 2i\sin(u/2)e^{-iu/2}$, we set $e^{i\phi} := i\operatorname{sgn}(\sin(u/2))e^{-iu/2}$ and write
\[
 M_{-u}\mathcal{U}_{-t} M_u \mathcal{U}_t
 = \exp\!\Bigl(t\bigl((1 - e^{-iu})\mathcal{S} - (1 - e^{iu})\mathcal{S}^{-1}\bigr)\Bigr)
 = \exp\!\Bigl(\tfrac{a}{2}\bigl(e^{i\phi}\mathcal{S} - e^{-i\phi}\mathcal{S}^{-1}\bigr)\Bigr).
\]
Conjugating by the diagonal unitary $(M_\phi)_{j,j} := e^{i\phi j}$ preserves entry moduli and maps $e^{i\phi}\mathcal{S}$ to $\mathcal{S}$, so $|(\mathcal{U}_{-t}M_u \mathcal{U}_t)_{i,j}| = |J_{i-j}(a)|$. Since exactly $k$ pairs $(i,j)$ satisfy $i < 0 \le j$ and $j - i = k$, the sum equals $\sum_{k=1}^\infty k J_k(a)^2$.

To evaluate this Bessel series in closed form, put
\[
 T_k := \frac{a^2}{2}\bigl(J_k(a)^2 + J_{k+1}(a)^2\bigr) - \frac{a}{2}(2k+1)J_k(a)J_{k+1}(a) \qquad (k \ge 0).
\]
From the recurrence $2k J_k(a) = a(J_{k-1}(a) + J_{k+1}(a))$, we factor $J_{k-1}^2 - J_{k+1}^2 = \frac{2k}{a}J_k(J_{k-1} - J_{k+1})$, which yields $T_{k-1} - T_k = k J_k(a)^2$. Since $T_k \to 0$ as $k \to \infty$, telescoping gives
\begin{equation}\label{eq:four-eval}
 \sum_{k=1}^{\infty} k J_k(a)^2 = T_0 = \frac{a^2}{2}\bigl(J_0(a)^2 + J_1(a)^2\bigr) - \frac{a}{2}J_0(a)J_1(a).
\end{equation}
For $0 \le a \le 1$, we have $T_0 = O(1)$ directly. For $a \ge 1$, the standard asymptotics $J_0(a) = \sqrt{\frac{2}{\pi a}}\cos(a - \frac{\pi}{4}) + O(a^{-3/2})$ and $J_1(a) = \sqrt{\frac{2}{\pi a}}\sin(a - \frac{\pi}{4}) + O(a^{-3/2})$ imply $J_0(a)^2 + J_1(a)^2 = \frac{2}{\pi a} + O(a^{-2})$ and $|aJ_0(a)J_1(a)| = O(1)$, yielding $T_0 = a/\pi + O(1)$. This completes \eqref{eq:four}.

\medskip
\noindent\emph{Step 2: Hook-correlation sum.} Let $K := \lfloor 10t\rfloor$ and integrate \eqref{eq:four} over $[-\pi,\pi]$ against $w_t(u) := \sum_{h=1}^K \log h\cos(hu)$ with measure $\frac{\dd u}{2\pi}$. On the left-hand side, orthogonality isolates $-\sum_{h=1}^K C_h\log h$. On the right-hand side, the Fourier coefficient
\[
 \int_{-\pi}^{\pi} |\sin(u/2)|\cos(hu)\,\frac{\dd u}{2\pi} = -\frac{2}{\pi(4h^2 - 1)}
\]
shows that $\frac{4t}{\pi}|\sin(u/2)|$ integrates to $-\frac{8t}{\pi^2}\sum_{h=1}^K \frac{\log h}{4h^2 - 1}$. To bound the $O(1)$ error, set $D_h^*(u) := \sum_{j=1}^h \cos(ju)$, which satisfies $\|D_h^*\|_{L^1([-\pi,\pi])} = O(\log(h+2))$. Summation by parts gives
\[
 w_t(u) = (\log K)\,D_K^*(u) - \sum_{h=1}^{K-1}\log\!\left(1 + \frac{1}{h}\right) D_h^*(u),
\]
and hence $\|w_t\|_{L^1} \lesssim \ell_t^2 + \sum_{h=1}^{K-1} h^{-1}\log(h+2) = O(\ell_t^2)$.

For the tail $h > 10t$, consider any pair $(i, j)$ with $h = j - i > 10t$, and let $r \in \{i, j\}$ be an endpoint of larger absolute value. Then $|r| > 5t$ and $h \le 2|r|$. Using the projection identity $\sum_{j'\ne r} P_t(r,j')^2 = m_r(1 - m_r)$ together with $m_r(1 - m_r) \le \min(m_r, 1 - m_r) \le \Prb(|X| \ge |r|)$, we obtain
\[
 \sum_{h > 10t} C_h \log h
 \le \sum_{|r| > 5t} \log(2|r|)\sum_{j' \ne r} P_t(r, j')^2
 \le \sum_{|r| > 5t} \log(2|r|)\sum_{|k| \ge |r|} J_k(2t)^2.
\]
By \eqref{eq:bessel-exp}, this tail decays exponentially in $t$, whereas $\sum_{h>10t} th^{-2}\log h = O(\ell_t)$. Therefore
\[
 2\sum_{h=1}^{\infty} C_h\log h = \frac{16t}{\pi^2}\sum_{h=1}^{\infty}\frac{\log h}{4h^2 - 1} + O(\ell_t^2).
\]

\medskip
\noindent\emph{Step 3: Comparing $D$ with $D_0$.} Differentiating $\E e^{iuX} = J_0(4t\sin(u/2))$ twice at $u = 0$ gives $\E X^2 = 2t^2$, hence $\E_t|\la| = t^2$ and $\E D^2 = 4t^2$. Apply \eqref{eq:em} to the first term of \eqref{eq:EtY-split} and compare with $D_0 = 2t(\cos A - \cos B)$ via the Fourier identities
\[
 |y| = \frac{2}{\pi}\int_0^{\infty}\bigl(1 - \cos(uy)\bigr)\frac{\dd u}{u^2}, \qquad
 \tfrac{1}{2}y^2\log|y| + c_0 y^2 = \int_0^{\infty}\bigl(\cos(uy) - 1 + \tfrac{1}{2}(uy)^2\ind_{u<1}\bigr)\frac{\dd u}{u^3},
\]
where $c_0 := \int_0^1 (\cos v - 1 + \frac{1}{2}v^2)v^{-3}\dd v + \int_1^\infty (\cos v - 1)v^{-3}\dd v$. Because $\E e^{iuD} = J_0(a)^2$, $\E e^{iuD_0} = J_0(2tu)^2$, and $\E D^2 = \E D_0^2 = 4t^2$, the $y^2$ terms cancel.

For $u \in (0, 1)$, we have $0 \le 2tu - a \le tu^3/12$ and $a \ge tu$. Since $|J_0(v)| = O((1 + v)^{-1/2})$ and $|J_0'(v)| = |J_1(v)| = O(v(1 + v)^{-3/2})$ for $v \ge 0$, the mean value theorem yields
\begin{align*}
 \bigl|J_0(a) - J_0(2tu)\bigr| &\le C\min\!\left(\frac{t^2 u^4}{(1 + tu)^{3/2}},\, \frac{1}{(1 + tu)^{1/2}}\right), \\
 \bigl|J_0(a)^2 - J_0(2tu)^2\bigr| &\le C\frac{t^2 u^4}{(1 + tu)^2} \le C\min(t^2 u^4,\, u^2),
\end{align*}
while both differences are at most $2$ for $u \ge 1$. Splitting the integrals at $u = t^{-1}$ and $u = 1$ gives
\begin{align*}
 \bigl|\E|D| - \E|D_0|\bigr|
 &\lesssim \int_0^{t^{-1}} t^2 u^2\dd u + \int_{t^{-1}}^{1} \dd u + \int_1^{\infty} \frac{\dd u}{u^2} = O(1), \\
 \bigl|\E\bigl[D^2\log|D| - D_0^2\log|D_0|\bigr]\bigr|
 &\lesssim \int_0^{t^{-1}} t^2 u\dd u + \int_{t^{-1}}^{1} \frac{\dd u}{u} + \int_1^{\infty} \frac{\dd u}{u^3} = O(\ell_t).
\end{align*}
Combining these bounds with Lemmas~\ref{lem:Yrho} and~\ref{lem:Sh} gives $\E_t Y_t = Ht + O(\ell_t^2)$.

Finally, since $m_i = \Prb(X > i)$ and $\rho_i = \Prb(Z > i)$ with $\E X = \E Z = 0$, the affine-rounding property $\E[(j - Z)_+] = \E[(j - X_0)_+]$ and symmetry of $X$ and $X_0$ yield
\[
 \sum_{i<j}(m_i - \rho_i) = \E\bigl[(j - Z)_+ - (j - X)_+\bigr] = \tfrac{1}{2}\bigl(\E|X_0 - j| - \E|X - j|\bigr) = \frac{1}{\pi}\int_0^{\infty} \cos(uj)\bigl(J_0(a) - J_0(2tu)\bigr)\frac{\dd u}{u^2}.
\]
Splitting at $u = t^{-1}, t^{-1/3}, 1$ and inserting our bound on $|J_0(a) - J_0(2tu)|$ gives
\[
 \left|\sum_{i<j}(m_i - \rho_i)\right|
 \lesssim \int_0^{t^{-1}} tu\dd u + \int_{t^{-1}}^{t^{-1/3}} t^{1/2}u^{1/2}\dd u + \int_{t^{-1/3}}^{1} t^{-1/2}u^{-5/2}\dd u + \int_1^{\infty}\frac{\dd u}{u^2} = O(1),
\]
uniformly in $j \in \Z$ and $t > 0$.
\end{proof}

\subsection{Truncation, crossing variance, and proof of Theorem~\ref{thm:typical}}

Assume $t \ge 3$, and put $N_0 := \lceil 2t + t^{1/3}\ell_t^2\rceil$, $B := [-N_0, N_0 - 1] \cap \Z$, and $L := 2N_0$. By \eqref{eq:bessel-exp}, $(k - 2t)^{3/2}t^{-1/2} \ge \ell_t^3$ for $k \ge N_0$, so $m_k$ and $1 - m_{-1-k}$ decay faster than every inverse power of $t$ outside $B$.

Because $P_t(i,j)$ decays like $|i - j|^{-1}$ in the bulk and spreads over the Airy scale $t^{1/3}$ near $\pm 2t$, the variance of the particle count in any finite interval $I \subset \Z$ grows only logarithmically in $|I|$.

\begin{lemma}[Interval crossing bound]\label{lem:interval}
For every finite interval $I \subset \Z$ of length $h \ge 1$ and every $t \ge 3$,
\[
 \sum_{i\in I,\, j\notin I} P_t(i,j)^2 \le C\log(2 + h).
\]
\end{lemma}

\begin{proof}
For $|i| \le 4t$, set $d_i := t^{1/3} + ||i| - 2t|$. We first establish the uniform Bessel estimates
\begin{equation}\label{eq:bessel-unif}
 |J_i(2t)| \le C(td_i)^{-1/4}, \qquad |J'_i(2t)| \le Ct^{-3/4} d_i^{1/4}.
\end{equation}
By $J_{-i} = (-1)^i J_i$, we may assume $i \ge 0$ and write
\[
 J_i(2t) = \frac{1}{\pi}\int_0^\pi \cos\varphi(x)\dd x, \qquad
 J'_i(2t) = -\frac{1}{\pi}\int_0^\pi \sin x\sin\varphi(x)\dd x,
\]
with phase $\varphi(x) := 2t\sin x - ix$, so that $\varphi'(x) = 2t\cos x - i$ and $\varphi''(x) = -2t\sin x$. Recall van der Corput's bounds on an interval where $a$ is bounded and monotone: if $\varphi'$ is monotone and $|\varphi'| \ge \alpha$, then $|\int a e^{i\varphi}| \le C\alpha^{-1}\sup|a|$; if $|\varphi''| \ge \beta$, then $|\int a e^{i\varphi}| \le C\beta^{-1/2}(\sup|a| + \TV(a))$.

On $[3\pi/4, \pi]$, we have $|\varphi'(x)| = i - 2t\cos x \ge t$, so the first-derivative bound contributes $O(t^{-1})$ to both $J_i(2t)$ and $J'_i(2t)$. Since $d_i \ge t^{1/3}$, this is well within \eqref{eq:bessel-unif}. We treat $[0, 3\pi/4]$ in two cases.

\emph{Case 1: Edge regime ($|i - 2t| \le t^{1/3}$, so $d_i \asymp t^{1/3}$).} Integrating trivially on $[0, 4t^{-1/3}]$ gives $O(t^{-1/3})$ for $J_i$ and $O(t^{-2/3})$ for $J'_i$. On each dyadic interval $[s, 2s] \subset [4t^{-1/3}, 3\pi/4]$, we have $|\varphi'(x)| \gtrsim ts^2$ and $\sin x \le 2s$. The first-derivative bound therefore contributes $O(t^{-1}s^{-2})$ to $J_i$ and $O(t^{-1}s^{-1})$ to $J'_i$. Summing over dyadic $s \ge 4t^{-1/3}$ yields $O(t^{-1/3})$ and $O(t^{-2/3})$, matching \eqref{eq:bessel-unif}.

\emph{Case 2: Away from the edge ($|i - 2t| > t^{1/3}$).} Put $b := \sqrt{|i-2t|/t}$, so that $tb^3 > 1$ and $d_i \asymp tb^2$.

Suppose first that $i > 2t$. Then $|\varphi'(x)| = (i - 2t) + 2t(1 - \cos x) \ge tb^2$ on $[0, 3\pi/4]$. For $J_i(2t)$, the first-derivative bound gives $O(t^{-1}b^{-2})$. For $J'_i(2t)$, we split $[0, 3\pi/4]$ into $[0, \min(b, 3\pi/4)]$ and dyadic intervals $[s, 2s] \subset [b, 3\pi/4]$. On the first interval, $\sin x \le b$ and $|\varphi'| \ge tb^2$ yield $O(t^{-1}b^{-1})$; on each dyadic interval $[s, 2s]$, $\sin x \le 2s$ and $|\varphi'| \gtrsim ts^2$ yield $O(t^{-1}s^{-1})$, which sums to $O(t^{-1}b^{-1})$. Since $tb^3 > 1$, we have $t^{-1}b^{-2} < (tb)^{-1/2} \asymp (td_i)^{-1/4}$ and $t^{-1}b^{-1} < b(tb)^{-1/2} \asymp t^{-3/4}d_i^{1/4}$, establishing \eqref{eq:bessel-unif}.

Suppose now that $i < 2t$. The stationary point $\arccos(i/(2t))$ lies in $[b/2, 4b]$, and we split $[0, 3\pi/4]$ into three subintervals (with the third empty when $4b \ge 3\pi/4$, and splitting the middle interval at $\pi/2$ for monotonicity of $\sin x$):
\begin{align*}
 [0, \min(b/2, 3\pi/4)] &: \quad |\varphi'| \gtrsim tb^2,\;\; \sin x \le b/2 \implies O(t^{-1}b^{-2}) \text{ and } O(t^{-1}b^{-1}), \\
 [b/2, \min(4b, 3\pi/4)] &: \quad |\varphi''| \gtrsim tb,\;\; \sin x \lesssim b \implies O\bigl((tb)^{-1/2}\bigr) \text{ and } O\bigl(b(tb)^{-1/2}\bigr), \\
 [4b, 3\pi/4] &: \quad |\varphi'| \gtrsim ts^2 \text{ on } [s, 2s] \implies O(t^{-1}b^{-2}) \text{ and } O(t^{-1}b^{-1}).
\end{align*}
Because $tb^3 > 1$, the stationary-phase middle interval dominates in both bounds, completing the proof of \eqref{eq:bessel-unif}.

Substituting $J_{i+1}(2t) = \frac{i}{2t}J_i(2t) - J'_i(2t)$ into \eqref{eq:kernel} yields
\[
 t\bigl(J_i(2t)J_{j+1}(2t) - J_{i+1}(2t)J_j(2t)\bigr) = -\tfrac{1}{2}(i - j)J_i(2t)J_j(2t) + t\bigl(J'_i(2t)J_j(2t) - J_i(2t)J'_j(2t)\bigr).
\]
Dividing by $i - j$, squaring, and inserting \eqref{eq:bessel-unif} gives, for $i \ne j$ with $|i|, |j| \le 4t$,
\begin{equation}\label{eq:Pt-bound}
 P_t(i,j)^2 \le C\left(\frac{1}{t\sqrt{d_i d_j}} + \frac{\sqrt{d_i/d_j} + \sqrt{d_j/d_i}}{(i - j)^2}\right).
\end{equation}
Pairs with $\max(|i|, |j|) > 4t$ contribute exponentially little via $\sum_{j\ne i} P_t(i,j)^2 = m_i(1 - m_i)$ and \eqref{eq:bessel-exp}.

Before summing \eqref{eq:Pt-bound}, observe that for any finite set $A \subset \Z$,
\begin{equation}\label{eq:dm-sum}
 \sum_{m\in A} d_m^{-1/2} \le C\sqrt{|A|}.
\end{equation}
Indeed, $d_m \ge 1 + ||m| - 2t|$, and at most four integers $m \in \Z$ share each value of $\lfloor ||m| - 2t| \rfloor = k \ge 0$; thus $\sum_{m\in A} d_m^{-1/2} \le 4\sum_{k=0}^{\lceil |A|/4\rceil} (1 + k)^{-1/2} \le C\sqrt{|A|}$. In particular, the first term of \eqref{eq:Pt-bound} summed over $|i|, |j| \le 4t$ is at most $Ct^{-1}(\sum_{|i|\le 4t} d_i^{-1/2})^2 = O(1)$.

For the second term of \eqref{eq:Pt-bound}, every crossing pair $(i, j)$ with $i \in I$ and $j \notin I$ straddles one of the two endpoints $e$ of $I$. Fix an endpoint $e$ and group crossing pairs by dyadic distance $r \le |i - j| < 2r$ with $r = 2^\ell$ ($\ell \ge 0$). Then $i$ ranges over a subset $A_r \subset I$ of size $|A_r| \le s := \min(h, 2r)$, and $j$ ranges over a subset $B_r \subset I^c$ of size $|B_r| \le 2r$, with $|m - e| < 2r$ for all $m \in A_r \cup B_r$.

If $\min(|e - 2t|, |e + 2t|) > 4r$ or $r < t^{1/3}$, the triangle inequality gives $d_m \asymp d_e$ for every $m \in A_r \cup B_r$, hence $d_i \asymp d_j$ and
\[
 \frac{1}{r^2}\sum_{i\in A_r,\, j\in B_r} \left(\sqrt{\frac{d_i}{d_j}} + \sqrt{\frac{d_j}{d_i}}\right)
 \lesssim \frac{|A_r|\cdot |B_r|}{r^2} \le \frac{2s}{r}.
\]
Otherwise, $\min(|e - 2t|, |e + 2t|) \le 4r$ and $r \ge t^{1/3}$, so $d_m \le 7r$ for all $m \in A_r \cup B_r$. Applying \eqref{eq:dm-sum} to both sets gives
\begin{align*}
 \frac{1}{r^2}\Bigl(\sum_{i\in A_r} d_i^{1/2}\Bigr)\Bigl(\sum_{j\in B_r} d_j^{-1/2}\Bigr)
 &\lesssim \frac{1}{r^2}\bigl(sr^{1/2}\bigr)\bigl((2r)^{1/2}\bigr) \asymp \frac{s}{r}, \\
 \frac{1}{r^2}\Bigl(\sum_{i\in A_r} d_i^{-1/2}\Bigr)\Bigl(\sum_{j\in B_r} d_j^{1/2}\Bigr)
 &\lesssim \frac{1}{r^2}\bigl(s^{1/2}\bigr)\bigl(2r\cdot r^{1/2}\bigr) \asymp \sqrt{\frac{s}{r}}.
\end{align*}
Since $s/r \le 2$, both bounds are $O(\sqrt{s/r})$. Summing over dyadic $r = 2^\ell$: the $O(\log(2+h))$ scales with $2r \le h$ contribute $O(1)$ each, while the scales with $2r > h$ have $s = h$ and form a geometric series $\sum_{2r > h}\sqrt{h/r} = O(1)$. The total sum is therefore $O(\log(2+h))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:typical}]
Keep $x_i := \eta_i - \rho_i$, $U_j := \sum_{i<j} x_i$, and $X_I := \sum_{i\in I} x_i$. Let $\mathcal{E}_B := \{\eta_i = \eta_i^0 \text{ for all } i \notin B\}$. By symmetry and \eqref{eq:bessel-exp}, we have
\[
 \Prb_t(\mathcal{E}_B^c) \le 2\sum_{i\ge N_0} m_i = 2\sum_{r>N_0}(r - N_0)J_r(2t)^2 = O_K(t^{-K})
\]
for every fixed $K > 0$.

Under $\Pl_{\mathrm{Pois}(t^2)}$, let $I \subset B$ be any interval and $A_I$ the coordinate projection onto $I$. The particle count $N_I = \sum_{i\in I}\eta_i$ has probability generating function
\[
 \E_t\bigl[z^{N_I}\bigr] = \det\bigl(1 + (z - 1)A_I P_t A_I\bigr) = \prod_r (1 - \alpha_r + \alpha_r z),
\]
where $\alpha_r \in [0,1]$ are the eigenvalues of $A_I P_t A_I$. Hence $N_I$ is distributed as a sum of independent Bernoulli variables with mean $\sum_{i\in I} m_i$ and variance
\[
 \Var_t(N_I) = \tr(A_I P_t) - \tr(A_I P_t A_I P_t) = \sum_{i\in I,\, j\notin I} P_t(i,j)^2 \le C\ell_t
\]
by Lemma~\ref{lem:interval}. Since \eqref{eq:m-rho-cum} gives $|\sum_{i\in I}(m_i - \rho_i)| \le 2C$, Bernstein's inequality and a union bound over the $O(t^2)$ subintervals $I \subset B$ show that for every $K > 0$ there is $C_K > 0$ such that
\[
 \mathcal{G}_K := \bigl\{|X_I| \le C_K\ell_t \text{ for all intervals } I \subset B\bigr\}
\]
satisfies $\Prb_t(\mathcal{G}_K^c) = O_K(t^{-K})$.

Introduce the truncated quadratic energy on $\{0,1\}^B$,
\[
 Q_B(\eta) := \sum_{h=2}^{L-1} c_h \sum_{a\in\Z} X_{[a,a+h)\cap B}^2.
\]
On $\mathcal{E}_B \cap \mathcal{G}_K$, the sequence $x$ is supported in $B$ with $X_B = 0$, so $U_j = 0$ outside $(-N_0, N_0)$ and $|U_j| = |X_{[-N_0,j)}| \le C_K\ell_t$ on $B$. We expand $Y_t(\Lambda) = Y(\rho) + (Y_t(\Lambda) - Y(\rho))$ via \eqref{eq:Y-expand} into three terms:
\begin{enumerate}
\item By Lemma~\ref{lem:Yrho}, $Y(\rho) = \frac{8t}{\pi^2}\log(2\pi) + O(\ell_t)$.
\item By Lemma~\ref{lem:first-var}, $\sum_{j\in B} |\eps_j| = O(1)$. For the $O(t^{1/3}\ell_t^2)$ exterior sites with $2t < |j| \le N_0$, the inequality $\operatorname{arcosh}(1 + u) \le \sqrt{2u}$ ($u \ge 0$) gives $\gamma_j \lesssim t^{-1/3}\ell_t$, hence $\sum_{j\in B}\gamma_j = O(\ell_t^3)$ and $|-2\sum_{i\in B} V_i x_i| \le C_K\ell_t^4$.
\item By Proposition~\ref{prop:second-diff}, the quadratic form equals $-\frac{8t}{\pi^2}\log 2 + Q_B(\Lambda) + O_K(\ell_t^2)$.
\end{enumerate}
Summing these three contributions gives, on $\mathcal{E}_B \cap \mathcal{G}_K$,
\begin{equation}\label{eq:Yt-QB}
 Y_t(\Lambda) = B_0 t + Q_B(\Lambda) + O_K(\ell_t^4).
\end{equation}

Define the clipped functional $\widetilde{Q}_B$ on $\{0,1\}^B$ by replacing each $X_I$ in $Q_B$ with $\operatorname{clip}_{C_K\ell_t}(X_I) := \max(-C_K\ell_t, \min(C_K\ell_t, X_I))$ before squaring. Flipping one coordinate $\eta_i$ ($i \in B$) shifts each $X_I$ containing $i$ by $\pm 1$, changing $\operatorname{clip}_{C_K\ell_t}(X_I)^2$ by at most $2C_K\ell_t + 1$. Because $i$ lies in $h$ intervals $[a, a+h)$ and $c_h \le 2h^{-2}$, the functional $\widetilde{Q}_B$ is Hamming-Lipschitz with constant
\[
 L_{\mathrm{Lip}} := (2C_K\ell_t + 1)\sum_{h=2}^{L-1} h c_h = O_K(\ell_t^2).
\]

Recall that a probability measure $\nu$ on $\{0,1\}^B$ is \emph{strong Rayleigh} if its generating polynomial $\sum_\eta \nu(\eta)\prod_{i\in B} z_i^{\eta_i}$ has no zeros when $\operatorname{Im} z_i > 0$ for all $i \in B$. Restricting a real determinantal projection measure to $B$ preserves the strong Rayleigh property. By symmetry, $m_B := \E_t[\sum_{i\in B}\eta_i] = N_0 \asymp t$. Pemantle and Peres~\cite[Theorem~3.2]{PP14} proved that every $1$-Lipschitz functional $F$ satisfies $\Prb(F - \E F > u) \le 3\exp(-u^2/(16(u + 2m_B)))$. Applying this to $\pm\widetilde{Q}_B/L_{\mathrm{Lip}}$ with $u := \sqrt{t}\,\ell_t^3/L_{\mathrm{Lip}}$ yields
\[
 \Prb_t\bigl(|\widetilde{Q}_B - \E_t\widetilde{Q}_B| > \sqrt{t}\,\ell_t^3\bigr) \le 6\exp\!\left(-\frac{u^2}{16(u + 2m_B)}\right) \le 6\exp\bigl(-c_K\ell_t^2\bigr).
\]

To identify $\E_t\widetilde{Q}_B$, note that on $\mathcal{E}_B \cap \mathcal{G}_K$ we have $\widetilde{Q}_B(\Lambda) = Q_B(\Lambda) = Y_t(\Lambda) - B_0 t + O_K(\ell_t^4)$. Outside this event, we have the deterministic bound $|\widetilde{Q}_B| \le 2L(\log 2)C_K^2\ell_t^2 = O_K(t\ell_t^2)$. Moreover, every hook length of $\Lambda$ is at most $|\Lambda|$, so $|Y_t(\Lambda)| \le t^2 + 2|\Lambda|\log t + 2|\Lambda|\log(|\Lambda| + 1)$, which gives $\E_t[Y_t(\Lambda)^2] = O(t^4\log^2 t)$ for $|\Lambda| \sim \mathrm{Pois}(t^2)$. Fixing $K = 10$ and applying Cauchy--Schwarz on $(\mathcal{E}_B \cap \mathcal{G}_K)^c$ yields
\[
 \bigl|\E_t\widetilde{Q}_B - (\E_t Y_t - B_0 t)\bigr|
 \lesssim \ell_t^4 + \bigl(t\ell_t^2 + t^2\log t\bigr)\Prb_t\bigl((\mathcal{E}_B \cap \mathcal{G}_{10})^c\bigr)^{1/2}
 = O(\ell_t^4).
\]
By Lemma~\ref{lem:mean}, we therefore have $\E_t\widetilde{Q}_B = (H - B_0)t + O(\ell_t^4)$. Substituting back into \eqref{eq:Yt-QB} gives
\[
 \Prb_t\bigl(|Y_t(\Lambda) - Ht| > 2\sqrt{t}\,\ell_t^3\bigr) \le 6\exp\bigl(-c\ell_t^2\bigr) + O(t^{-10}).
\]
Conditioning on $|\Lambda| = n = t^2$ multiplies probabilities by $\Prb(\mathrm{Pois}(n) = n)^{-1} = O(t)$, and at size $n$ we have $Y_t(\la) - I_n(\la) = O(\ell_t)$. Therefore
\[
 \Pl_n\bigl(|I_n - H\sqrt{n}| > 3n^{1/4}\log^3(n + 2)\bigr) = O(n^{-9/2}).
\]
Since this bound is summable over $n \ge 1$, the Borel--Cantelli lemma completes the proof under any coupling across ranks.
\end{proof}

\section{Consequences for Kronecker coefficients}\label{sec:kron}

Both parts of Theorem~\ref{thm:kron} follow from Theorems~\ref{thm:max} and~\ref{thm:typical}. For maximal triples, two elementary consequences of character orthogonality, due to Pak, Panova and Yeliussizov~\cite{PPY19}, compare $K_n$ with $M_n$. For independent Plancherel triples, character orthogonality evaluates the variance of the normalized ratio $R := n!\,g(\la,\mu,\nu)/(f^\la f^\mu f^\nu)$ in closed form as $\sum_{C\ne\{1\}} |C|^{-1} = O(n^{-2})$, which is immediately summable for Borel--Cantelli.

\begin{proof}[Proof of Theorem~\ref{thm:kron}]
\emph{Part (1).} Character orthogonality gives $\sum_{\gamma\vdash n} g(\alpha,\beta,\gamma)f^\gamma = f^\alpha f^\beta$. In particular, $g(\la,\mu,\nu)f^\nu \le f^\la f^\mu$ and $g(\la,\mu,\nu)f^\mu \le f^\la f^\nu$. Multiplying and taking square roots yields $g(\la,\mu,\nu) \le f^\la$, and by symmetry $g(\la,\mu,\nu) \le \min(f^\la, f^\mu, f^\nu)$.

Hence $K_n \le M_n$. For the lower bound, fix $\la$ with $f^\la = M_n$. The identity $\sum_{\nu\vdash n} g(\la,\la,\nu)f^\nu = M_n^2$, the Cauchy--Schwarz inequality and Burnside's identity give $\sum_{\nu\vdash n} g(\la,\la,\nu)^2 \ge M_n^4/n!$, so some $\nu$ has $g(\la,\la,\nu) \ge M_n^2/\sqrt{|\Pp_n|\,n!}$~\cite[Proposition~3.5]{PPY19}. Therefore $M_n^2/\sqrt{|\Pp_n|\,n!} \le K_n \le M_n$, and Theorem~\ref{thm:max} together with $\log|\Pp_n| = (\pi\sqrt{2/3}+o(1))\sqrt{n}$ gives part~(1).

\medskip
\noindent\emph{Part (2).} Let $\la, \mu, \nu \sim \Pl_n$ be independent and set $R := n!\,g(\la,\mu,\nu)/(f^\la f^\mu f^\nu)$. Recall $g(\la,\mu,\nu) = \frac{1}{n!}\sum_{\sigma\in S_n} \chi^\la(\sigma)\chi^\mu(\sigma)\chi^\nu(\sigma)$, the regular-character identity $\sum_{\theta\vdash n} f^\theta\chi^\theta(\sigma) = n!\ind_{\{\sigma=1\}}$, and column orthogonality $\sum_{\theta\vdash n} \chi^\theta(\sigma)\chi^\theta(\tau) = z_\sigma\ind_{\{\sigma\sim\tau\}}$, where $z_\sigma := n!/|C_\sigma|$ is the centralizer size of the conjugacy class $C_\sigma$. Summing over $\la, \mu, \nu \vdash n$ gives
\begin{align*}
 \E R &= \frac{1}{(n!)^2}\sum_{\la,\mu,\nu\vdash n} f^\la f^\mu f^\nu g(\la,\mu,\nu)
 = \frac{1}{(n!)^3}\sum_{\sigma\in S_n}\Bigl(\sum_{\theta\vdash n} f^\theta\chi^\theta(\sigma)\Bigr)^3 = 1, \\
 \E R^2 &= \frac{1}{n!}\sum_{\la,\mu,\nu\vdash n} g(\la,\mu,\nu)^2
 = \frac{1}{(n!)^3}\sum_{\sigma,\tau\in S_n}\Bigl(\sum_{\theta\vdash n} \chi^\theta(\sigma)\chi^\theta(\tau)\Bigr)^3
 = \frac{1}{(n!)^3}\sum_C |C|^2 z_C^3
 = \sum_C \frac{1}{|C|},
\end{align*}
where $C$ ranges over all conjugacy classes of $S_n$. Therefore $\E[(R - 1)^2] = \sum_{C\ne\{1\}} |C|^{-1}$.

Group nontrivial classes $C$ by their \emph{support} $s \in \{2,\ldots,n\}$, the number of non-fixed letters. Each class of support $s$ corresponds to a partition $\tau \vdash s$ with all parts at least $2$, giving $|C|^{-1} = z_\tau/(n)_s$ with $(n)_s := n(n-1)\cdots(n-s+1)$. For $s = 2$ and $s = 3$, the contributions are $\binom{n}{2}^{-1} = O(n^{-2})$ and $3/(n)_3 = O(n^{-3})$.

For $s \ge 4$, write $k_j$ for the multiplicity of part $j$ in $\tau$. Since $\sum_{j\ge 2} jk_j = s$, $\sum_{j\ge 2} k_j \le \lfloor s/2\rfloor$, and $j^{1/j} \le 3^{1/3}$ for all integers $j \ge 2$, we have
\[
 z_\tau = \prod_{j\ge 2} j^{k_j} k_j! \le 3^{s/3}\lfloor s/2\rfloor! \le 3^{s/3} s^{s/2}.
\]
Using $(n)_s \ge (n/e)^s$, setting $C_0 := 3^{1/3}e$, and noting that at most $2^s$ partitions have size $s$, we obtain for $n > (4C_0)^2$
\[
 \sum_{s=4}^{n}\sum_{\operatorname{supp}(C)=s} \frac{1}{|C|}
 \le \sum_{s=4}^{n} 2^s\left(\frac{C_0\sqrt{s}}{n}\right)^s
 \le \sum_{s=4}^{n}\left(\frac{2C_0}{\sqrt{n}}\right)^s
 \le 2\left(\frac{2C_0}{\sqrt{n}}\right)^4 = O(n^{-2}).
\]
Hence $\E[(R - 1)^2] = O(n^{-2})$. For every fixed $\eps > 0$, Chebyshev's inequality gives $\Prb(|R - 1| > \eps) = O_\eps(n^{-2})$, which is summable in $n$. By the Borel--Cantelli lemma, applied with $\eps = 1/k$ for every integer $k \ge 1$, $R \to 1$ almost surely under any coupling across ranks; in particular $g > 0$ eventually and $\log R = o(1)$. Writing $\log g = \frac{1}{2}\log(n!) - \frac{1}{2}(I_n(\la) + I_n(\mu) + I_n(\nu)) + \log R$ and applying Theorem~\ref{thm:typical} yields the pointwise law.

Finally, $\sum_{\la,\mu,\nu\vdash n} g(\la,\mu,\nu)^2 = n!\,\E R^2 = n!(1 + O(n^{-2}))$. Thus the probability measure $\mathrm{Kr}_n$ proportional to $g^2$ has density $\alpha_n R^2$ with respect to $\Pl_n^{\otimes 3}$, where $\alpha_n := (\E R^2)^{-1} = 1 + O(n^{-2})$. Applying the triangle inequality and Cauchy--Schwarz gives
\begin{align*}
 \dTV\bigl(\mathrm{Kr}_n, \Pl_n^{\otimes 3}\bigr)
 &= \frac{1}{2}\E|\alpha_n R^2 - 1| \\
 &\le \frac{\alpha_n}{2}\Bigl(\E\bigl[(R - 1)^2\bigr] + 2\E|R - 1|\Bigr) + \frac{1}{2}|\alpha_n - 1| = O(n^{-1}). \qedhere
\end{align*}
\end{proof}

\section{Finite-\texorpdfstring{$n$}{n} data and final remarks}\label{sec:finite}

\subsection{Numerical data}

Evaluating the zeta series \eqref{eq:d-zeta} in $40$-digit arithmetic gives
\begin{align*}
 \dmax &= 0.70034234613444866567358437495\ldots, \\
 H &= 1.87702830628321\ldots, \qquad H - 2\dmax = 0.47634361401431\ldots.
\end{align*}
Table~\ref{tab:numerics} compares the exact maximal deficit $n^{-1/2}\log(\sqrt{n!}/M_n)$ (computed exhaustively over $\Pp_n$ for $n \le 45$) with the rounding partition $\la_{\mathrm{rnd}}$ up to $n = 10^{10}$, together with its normalized removable-corner count approaching $4/\pi \simeq 1.2732$. For comparison, under Plancherel measure, integrating $\Prb_{\sine_{p(x)}}(\eta_0 = 0, \eta_1 = 1) = p(1 - p) + \frac{\sin^2(\pi p)}{\pi^2}$ over $[-2,2]$ yields the strictly smaller removable-corner density $32/(3\pi^2) \simeq 1.0808$. The programs that compute the numbers of this section accompany the paper.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
$n$ & $n^{-1/2}\log(\sqrt{n!}/M_n)$ & $n^{-1/2}\log(\sqrt{n!}/f^{\la_{\mathrm{rnd}}})$ & $\#\{\text{corners}(\la_{\mathrm{rnd}})\}/\sqrt{n}$ & $\log(\sqrt{n!}/f^{\la_{\mathrm{rnd}}}) - \dmax\sqrt{n}$ \\
\midrule
$15$      & $0.351711$ & $0.399645$ & $1.0328$ & $-1.165$ \\
$25$      & $0.394601$ & $0.410265$ & $1.2000$ & $-1.450$ \\
$35$      & $0.433502$ & $0.433570$ & $1.1832$ & $-1.578$ \\
$45$      & $0.459847$ & $0.462047$ & $1.1926$ & $-1.599$ \\
$100$     & ---        & $0.517688$ & $1.2000$ & $-1.827$ \\
$400$     & ---        & $0.587060$ & $1.2500$ & $-2.266$ \\
$1{,}600$ & ---        & $0.640458$ & $1.2500$ & $-2.395$ \\
$6{,}400$ & ---        & $0.666749$ & $1.2625$ & $-2.687$ \\
$25{,}600$& ---        & $0.679615$ & $1.2688$ & $-3.316$ \\
$10^6$    & ---        & $0.695667$ & ---      & $-4.68$  \\
$10^8$    & ---        & $0.699742$ & ---      & $-6.00$  \\
$10^{10}$ & ---        & $0.700274$ & ---      & $-6.82$  \\
\midrule
$\infty$  & $0.700342$ & $0.700342$ & $1.2732$ & --- \\
\bottomrule
\end{tabular}
\medskip
\caption{Exact maximal dimension deficits ($n \le 45$) alongside the rounding partition $\la_{\mathrm{rnd}}$ of Section~\ref{subsec:rounding} (computed via the hook-length formula up to $n = 25{,}600$ and FFT autocorrelation of Maya indicators for $n \ge 10^6$).}
\label{tab:numerics}
\end{table}

\subsection{Subleading order and exact maximizers}

The rightmost column of Table~\ref{tab:numerics} shows a steady logarithmic drift in the unnormalized excess $\log(\sqrt{n!}/f^{\la_{\mathrm{rnd}}}) - \dmax\sqrt{n}$: from $n = 100$ to $n = 10^{10}$, the excess moves from $-1.83$ to $-6.82$, roughly like $-\frac{1}{4}\log n$ (which shifts by $-4.61$ over eight decades). Theorem~\ref{thm:max} restricts $\log M_n - (\frac{1}{2}\log(n!) - \dmax\sqrt{n})$ only to the window $[-O(n^{1/4}),\, O(n^{1/3}\log n)]$.

At this order the rounding partition is not optimal. The Sturmian energy $e_\infty(p) := \sum_{h\ge2} c_h\, q(hp)$ of a single density has a cusp at every rational $p$: at $p = \frac12$, the even $h \le 1/|\eps|$ give $e_\infty(\frac12 + \eps) - e_\infty(\frac12) = (\frac12 + o(1))|\eps|\log(1/|\eps|)$, since $c_h = h^{-2} + O(h^{-4})$. So near $x = 0$, where $p(x)$ passes through $\frac12$, it pays to lock the configuration into the alternating pattern $1010\cdots$ over a stretch, a facet, and to restore the size of the diagram elsewhere. Every rational density offers such a facet, which suggests that exact maximizers form a devil's staircase of facets at rational densities, as in mode locking. We conjecture that $\log M_n - \log f^{\la_{\mathrm{rnd}}} \to \infty$, and it would be interesting to find its order, and how many exact maximizers exist at rank $n$ beyond conjugation.

\subsection{Intermediate-temperature ensembles}

For $\beta \in [0,\infty]$, consider the family of probability measures
\[
 \Prb_{n,\beta}(\la) := \frac{(f^\la)^\beta}{\sum_{\mu\vdash n} (f^\mu)^\beta},
\]
which interpolates between uniform partitions ($\beta = 0$), Plancherel measure ($\beta = 2$), and maximal representations ($\beta \to \infty$). In~\cite{Ver89}, Vershik asked for the asymptotics of the partition function $Z_n(\beta) := \sum_{\la\vdash n}(f^\la/\sqrt{n!})^\beta$. From the perspective of \eqref{eq:hero}, the natural open questions are to evaluate the free energy $\lim_{n\to\infty} n^{-1/2}\log Z_n(\beta)$ for all $\beta > 0$, identify the bulk local limit point processes interpolating between $\sine_{p(x)}$ and $\Sturm_{p(x)}$, prove a central limit theorem for $I_n(\Lambda_n)$ on scale $n^{1/4}$, and test whether the same Sturmian crystallization governs projective representations of $S_n$ (strict partitions).

\subsection{General Kronecker limit shapes}

Theorem~\ref{thm:kron}(1) leaves $\log K_n - \frac{1}{2}\log(n!)$ between $-(2\dmax + \pi/\sqrt6)\sqrt{n}$ and $-\dmax\sqrt{n}$, up to lower order. We expect $\log K_n = \frac{1}{2}\log(n!) - 3\dmax\sqrt{n} + o(\sqrt{n})$, with the maximum near $(\la^*,\la^*,\la^*)$ for a maximizer $\la^*$ (see also Slonim~\cite{Slo26} for related work on Kronecker coefficients of large degree). At balanced shapes the ratio $R = n!\,g(\la,\mu,\nu)/(f^\la f^\mu f^\nu)$ is close to $1$: for $\la = \mu = \nu = (9,8,7,6,5,4,4,3,2,1) \vdash 49$ it is $0.96$. A proof needs control of $R$ over all triples of large dimension, where $R$ need not be close to $1$. The transpositions contribute a factor of about $\exp(n^2 r_\la r_\mu r_\nu/2)$, where $r_\theta := \chi^\theta(\tau)/f^\theta$ at a transposition $\tau$, and this factor is large for skewed shapes. For $\la = \mu = \nu = (17,12,9,6,3,1,1) \vdash 49$, which has $f^\la \ge \sqrt{n!}\,e^{-1.47\sqrt{n}}$, one has $R = 38.6$.

For general triples of partitions converging to three distinct limiting shapes $(\Omega_1, \Omega_2, \Omega_3)$, determining the leading asymptotic functional governing $\log g(\la^{(n)}, \mu^{(n)}, \nu^{(n)})$---and identifying the boundary at which the coefficients begin to vanish---remains completely open.

\section*{AI statement}
The results in this paper grew out of tools and ideas encountered while exploring other problems, and the core mathematical arguments were obtained using GPT-6.2 Sol at high reasoning effort. The ideas and manuscript were further explored, developed, written, and expanded using Kimi K3.1 Pro (Max) on the \href{https://www.openmathmodel.org}{Open Math OS} platform, and audited with the assistance of several AI models. The author directed the work, has understood most of the key parts of the argument, but not all of them, and gratefully acknowledges the SAIR Foundation for providing access to Open Math OS.

\end{document}